\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\usepackage{mathtools,amssymb,amsthm,booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\proved}{{\normalfont\textsc{proved}}}
\newcommand{\pcert}{{\normalfont\textsc{proved given the certificate}}}
\newcommand{\cert}{{\normalfont\textsc{certified under stated hypotheses}}}
\newcommand{\numer}{{\normalfont\textsc{numerical}}}
\newcommand{\conj}{{\normalfont\textsc{conjecture}}}
\newcommand{\asserted}{{\normalfont\textsc{asserted by others}}}

\DeclareMathOperator{\tr}{tr}

\newcommand{\status}[2]{\par\nobreak\smallskip{\raggedright\noindent\textit{Status:} #1. \textit{Review:} #2.\par}\smallskip}
\newcommand{\heur}{{\normalfont\textsc{heuristic estimate}}}
\newcommand{\unrev}{{\normalfont\textit{not reviewed}}}

\newcommand{\bK}{(B_K)}

\title{Uniform lattice bounds towards the continuum for three-dimensional Wilson $SU(2)$ gauge theory:\\ a single seed statement at fixed physical size\\ --- conditional theorems, reductions, no-go results and numerical evidence}
\author{Alberto Francescato\thanks{Independent researcher. Contact: \href{mailto:altair_veyr@proton.me}{\texttt{altair\_veyr@proton.me}}.}\\ \small Independent researcher; Vega project (\texttt{mass\_gap\_YM})\\ \small Prepared with AI assistance; see Section~\ref{sec:decl}}
\date{Version 3, 23 December 2026 \quad --- \quad not peer reviewed; the continuum statement is not proved}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
In an earlier preprint \cite{Francescato2026v2} we proved, given computer-certified seeds with stated hypotheses, a volume-uniform gap and an area law for the Wilson $SU(2)$ theory in three dimensions at every bare coupling $\beta\in(0,1.80]$ (Theorems FB and AL; we cite them and do not repeat them). The continuum problem is the same question uniformly as $\beta\to\infty$ at fixed physical size. This note collects, with status labels, what the project knows about that question. Its thesis is that the uniform continuum gap, and confinement with a uniform physical string tension, follow from \emph{one} statement about a seed at fixed physical size: the excess free energy $\delta(N^3;\beta)=\log Z_{N^3}-N^3P(\beta)$ of the periodic torus is below $1/160$ on a band $t_*\le N/\beta\le t_{**}$ (Section~\ref{sec:CP}). We record the conditional theorems that reduce the problem to this statement (Theorems CP and CP$'$, Corollary K), a family of reductions of the seed to quantities that can be measured (a short-trace criterion, two slices and mutual information, rank-two doubling, a fourth-cumulant condition), the no-go results and controls that show which tools cannot work (exact $SU(2)$ in 2D to the continuum, $U(1)$ Villain in 3D where the seed fails, Ising in 2D, a Gaussian counterexample to a structural form of the needed regularity, monotonicity at the two ends), and the numerical evidence (no sustained growth of $\delta_{G2}$ from $n=4$ to $12$ at $\ell_m=8$; the edge of the budget near $\ell_m\approx8$; the Astra criterion at $\ell_m=9$; the G3/G4 anomaly undecided). The computation of 14 December (plan v2) and the certified seeds at fixed physical size are included, with the referees' reservations; a one-loop analysis of the ultraviolet increments is reported as not reviewed, and it is contradicted in sign by the new data. A certified node at $\beta=2$ (thin margins), a map of the central gap between the certificates and the ultraviolet control of Sussman and Alp\"oge, and a sufficient induction rule with three no-go results are also reported, each with its review status (the counterexamples exclude deductions of the step rule from the
specified reparametrization-invariant inputs, or from the stated
combination of reflection positivity, linear coupling dependence,
finite-volume regularity, seed ceilings and pointwise asymptotics); the $n=8$ data (not reviewed) are included: the seed is below $0.05$ at $3\sigma$ on seven of eight rays, and the pre-registered prediction for the sign of the trend is not falsified, with a $t$-dependent sign. A recent spectral criterion (OSA13, OSA14) improves thresholds (to $0.1301$) but does not touch the no-go. The statement is \emph{not} proved; we say exactly what is missing. Most of the material has been checked by model referees only, some not at all, and none by a human.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Thesis and scope}
Let $G=SU(2)$, with the Wilson weight $\exp(\tfrac\beta2\tr U_p)$ on a periodic cubic torus $N^3$ and normalised Haar measure, as in \cite{Francescato2026v2}. Write $F(N)=\log Z_{N^3}(\beta)$, $P(\beta)=\lim_{N\to\infty}F(N)/N^3$, and
\[
 \delta(N^3;\beta)=F(N)-N^3P(\beta)\ \ (\ge0),\qquad \Delta(N;\beta)=8F(N)-F(2N),
\]
the \emph{excess} (for fixed physical size, the Casimir free energy of the torus) and the \emph{doubling defect}. In three dimensions $\beta=4/(ag^2)$ (here $g^2=g_3^2$ has dimension of a mass), so a torus of side $N$ has physical side $\ell=g^2aN=4N/\beta$ in units of $1/g^2$, $m_{\rm phys}/g^2=\beta m_{\rm lat}/4$ and $\sigma_{\rm phys}/g^4=\beta^2\sigma_{\rm lat}/16$; the ratio $t=N/\beta$ is the physical size parameter. We call ``continuum gap'' in this note only the following lattice statement: \emph{a transfer-matrix gap $m$ with $m/g^2$ bounded below uniformly in the volume and in all large $\beta$}, i.e.\ uniformly as the lattice spacing tends to zero. A continuum conclusion additionally requires the construction of a limit theory and the passage of the estimates to the limit (Section~\ref{sec:missing}).

\begin{definition}[Seed statement (S)]\label{def:S}
There are $0<t_*<t_{**}$, $0<\eta<1/160$ (no loss of generality) and $N_0\ge3$ such that $\delta(N^3;\beta)\le\eta$ for every integer $N\ge N_0$ and every real $\beta$ with $t_*\le N/\beta\le t_{**}$.
\end{definition}

\noindent\textbf{Thesis.} Statement (S) implies, for every large $\beta$, a uniform gap $m/g^2>0.306/(4t_{**})$ and an area law with $\sigma/g^4\ge\log(1/(103.2\eta))/(32t_{**}^2)$ (Corollary~\ref{cor:band}). Replacing the band by a single ray $N_k/\beta_k=t_*$ costs a one-sided regularity hypothesis $\bK$ with a strict margin $\eta+3K\log\rho<1/160$, or its tail version (Theorem~CP$'$), which carries no physics of its own (Section~\ref{sec:K4}). Everything else in this note is either a reduction of (S) to something measurable, or evidence for or against it. We stress that this is a thesis about the \emph{structure} of the problem: (S) is open.

\subsection{Status labels}
We use the labels of \cite{Francescato2026v2}: \proved, \pcert, \cert, \numer, \conj, and add \heur\ for estimates without a proof. After a statement we give its \emph{review status} inside the project, with folder names in \texttt{typewriter}. Referees are language models of a family different from the author unless noted. \textbf{No result in this note has been reviewed by a human.} Several results have no review at all; this is stated each time. Results from folders without a declared review status are not used. Quotations from the manuscripts of Sussman and Alp\"oge \cite{SussmanAlpoge2026} are by statement and line of \texttt{sa-3d/src/YM3\_II.tex}; that manuscript is declared by its authors to be largely written by language models and not vetted.

\subsection{Structure}
Section~\ref{sec:setting} recalls the results at fixed $\beta$ and the facts used. Section~\ref{sec:CP} contains the conditional theorems. Section~\ref{sec:seed} lists the reductions of the seed. Section~\ref{sec:cseed} reports the certified seeds at fixed physical size. Section~\ref{sec:nogo} lists the no-go results and controls, Section~\ref{sec:num} the numerical evidence (including the plan v2) and Section~\ref{sec:uvpert} the perturbative analysis of route~B, Section~\ref{sec:middle} the map of the central gap and an induction rule with its no-go. Section~\ref{sec:missing} states what is missing. Section~\ref{sec:decl} is the statement on AI assistance and Table~\ref{tab:verif} summarises review status.

\paragraph{Changes in version 3 (23 December 2026).} Section~\ref{sec:rule} gains two no-go results for the induction rule $(R_G)$ (Propositions~\ref{prop:nogo15} and~\ref{prop:nogo17}) and a paragraph on their scope. They delimit two sets of inputs for a proof of $(R_G)$. The statements of the two older propositions of that section are made more precise, and one numerical observation is moved out of a proposition. The abstract, Section~\ref{sec:missing}, the attribution paragraph and Table~\ref{tab:verif} are adapted. We also add a pointer to a later article \cite{Francescato2026new}, which covers the interval $(1.80,2]$ at fixed $\beta$. No constant in an earlier theorem, proposition or certificate changes, and nothing here is progress towards the rule for the Wilson theory.

\paragraph{Changes in version 2 (17 December 2026).} Only Section~\ref{sec:num} and the corresponding phrases of the abstract and of the summary change, after a complete run at $n=12$, $\ell_m=9$ (not reviewed): ``flat $\delta_{G2}$'' is restricted to $\ell_m=8$ and stated as ``no sustained growth with $n$''; the $n=12$ data at $\ell_m=9$ and a measured upper limit for the budget edge at $n=12$ are added; the G3/G4 anomaly is downgraded from ``not confirmed'' to ``undecided''. No theorem, certificate or reduction changes.

\section{Setting and the results at fixed coupling}\label{sec:setting}

\paragraph{Earlier preprint results (cited, not repeated).} FB and AL are proved given the respective seed certificates on $0<\beta\le1.80$; see the reviews cited in the preprint, and RAL (GPT) for AL. The preprint \cite{Francescato2026v2} (hexagon:2612.00919v2, 13 December 2026; version~1 is \cite{Francescato2026v1}) proves, for every $\beta\in(0,1.80]$ and under the hypotheses of its certificate:
\begin{itemize}
\item \textbf{Theorem FB} (status \pcert): the physical transfer matrix on every square slice of side $M\ge4$ has a gap $m_M(\beta)\ge0.0765$ uniform in $M$, a unique limit along periodic tori in common dyadic windows, and an Osterwalder--Schrader reconstruction with a unique vacuum;
\item \textbf{Theorem AL} (status \pcert, ``correct with corrections, proved given the seed'' by a GPT referee): for rectangles in coordinate planes of the limit state, $0\le\langle W_C\rangle\le e^{-\sigma RT}$ with $\sigma\ge\Lambda/32>0.0170$.
\end{itemize}
These results are not peer reviewed, and the certificate hypotheses (H2)--(H5), (I1)--(I3), (N1) there are not all discharged. They concern a bounded range of bare coupling. They say nothing about $\beta\to\infty$ \cite{Francescato2026v2} (its section on limitations).

\paragraph{Sources.} Citations of Sussman and Alp\"oge refer to the local copy \texttt{sa-3d/src/YM3\_II.tex} by statement and line; the commit identifier of that file is not recorded in the project files (the bibliography entry records the snapshot of the PDF \texttt{YMM2}). The Hexagon identifier of \cite{Francescato2026v2} could not be verified on the web in the referee's session; the theorems were compared with the local source \texttt{paper-2026-v3/}.

\paragraph{Facts used.} Let $D_q(N)=q^3F(N)-F(qN)$ and $e(l)=2F(l,2l,2l)-F(2l,2l,2l)$ (with $F(a,b,c)=\log Z$ of the $a\times b\times c$ torus). We use the following four facts.
\begin{enumerate}
\item[(F1)] \emph{Telescope and growth} (\proved; refereed in \texttt{review-sa-bridge-routes-2/}). $\delta(N^3)=\sum_{s\ge0}q^{-3(s+1)}D_q(q^sN)$; in particular $0\le\Delta(N)\le8\delta(N^3)$. The real-ratio cubic inequality already appears in C-361-6(1) of \cite{SussmanAlpoge2026} (\texttt{YM3\_II.tex} l.\,26256), for $N\ge3$. Also $\Delta(l)=4x+2y+e(l)$ with $x,y\ge0$, so $e(l)\le\Delta(l)$ (\texttt{bh-foundation/}).
\item[(F2)] \emph{Gap criterion} (\proved; \texttt{paper-2026-v3/}; the ordinary doubling lemma, with coefficient $\log(500/147)/4>0.306$, for square slices $M\ge n$; the argument and arithmetic were checked by R2/R3 and \texttt{review-lemmaV}). If $\Delta(n;\beta)<1/20$ at one $n$, then the transfer matrix on every square slice of side $M\ge n$ has gap $m_{\rm lat}>0.306/n$ uniformly in the volume. In physical units, with $\ell=4n/\beta\le\Lambda$: $m/g^2>0.306/\Lambda$.
\item[(F3)] \emph{Area criterion} (\proved given the criterion; \texttt{bh-foundation/} \S3.4, refereed in \texttt{review-bh-foundation/}). If $0<x_0\le0.069$ and $e(l)\le x_0$ for an integer $l\ge3$, then every limit point $\nu$ of the periodic cubes of side $2^il$ satisfies $\nu(W_{R\times T})\le\theta^{RT/(2l^2)}$, $\theta=12.9\,x_0$.
\item[(F4)] \emph{Dichotomy of Sussman--Alp\"oge} (\asserted\ in C-361-6(2) for $l,N\ge3$). At fixed $\beta$ the conditions $e(l)\le0.069$ for one $l\ge3$, $\delta(N^3)\to0$ and $\delta(N^3)\le0.008625$ at one $N$ are equivalent, and otherwise $e>0.069$ everywhere (C-361-6(2), l.\,26257). This is used only to read results, not in a proof here.
\end{enumerate}

\section{From a ray to every large coupling}\label{sec:CP}

\subsection{The band form}
\begin{lemma}[Lemma A$'$: area growth, real ratio]\label{lem:Aprime}
For integers $N'\ge N\ge1$, $\rho=N'/N$ and every $\beta>0$: $\delta(N',N,N)\le\rho\,\delta(N^3)$, $\delta(N',N',N)\le\rho^2\delta(N^3)$ and $\delta(N'^3)\le(3\rho^2-3\rho+1)\,\delta(N^3)$.
\end{lemma}
\status{\proved\ (\texttt{continuum-push/} \S4.1); the real-ratio cubic inequality already appears in C-361-6(1) of \cite{SussmanAlpoge2026} (l.\,26256); the rectangular bounds use the proof of \texttt{continuum-push/} \S4.1; we make no priority claim for the finite-size principle or its formulation here}{\unrev\ as a standalone item; the proof is the one of Lemma~A of \texttt{sa-bridge-routes/}, whose review is recorded there; a numerical check of the 2D form on 891 exact Ising tori had maximal ratios $0.9241$ and $0.8571$ ($\le1$)}

\begin{corollary}[(S) implies gap and area law]\label{cor:band}
Assume (S) with $0<\eta<1/160$. For every $\beta>\max\{1/(t_{**}-t_*),N_0/t_*\}$ there is an integer $N$ with $t_*\le N/\beta\le t_{**}$ and $\Delta(N;\beta)\le8\eta<1/20$. Consequently (i) for every square slice of side $M\ge N$ the ordinary lemma gives $m_{\rm phys}/g^2>0.306/(4t_{**})$, and (ii) every weak limit point $\nu$ along the periodic cubes of side $2^iN$ satisfies, for fixed coordinate rectangles, $\nu(W_{R\times T})\le e^{-\sigma RT}$ with
\[
 \frac{\sigma}{g^4}=\frac{\sigma\beta^2}{16}\ \ge\ \frac{\log\bigl(1/(103.2\,\eta)\bigr)}{32\,t_{**}^2}\ \ge\ \frac{0.0137}{t_{**}^2}.
\]
\end{corollary}
\begin{proof}
Take $N=\lceil\beta t_*\rceil$, so $t_*\le N/\beta<t_*+1/\beta\le t_{**}$, and $N\ge N_0$. By (S) and (F1), $\Delta(N;\beta)\le8\delta(N^3;\beta)\le8\eta<1/20$, so (F2) with $\ell=4N/\beta\le4t_{**}$ gives (i). By (F1), $e(N)\le\Delta(N)\le8\eta=:x_0<0.05$; (F3) with $l=N$ gives $\sigma\ge\log(1/\theta)/(2N^2)$, $\theta=12.9\cdot8\eta=103.2\,\eta$. Multiplying by $\beta^2/16$ and using $N\le\beta t_{**}$ gives (ii). Since $8/160=1/20$ the strict seed margin suffices. The exact coefficients are $\log(200/129)/32$ and $\log(200/129)/2$ (for $\eta=1/160$, $103.2\eta=0.645=129/200$), bounded below by $0.0137$ and $0.2192$ respectively. These estimates are uniform as the lattice spacing tends to zero; a continuum conclusion additionally requires the construction of a limit theory and the passage of the estimates to the limit.
\end{proof}
\status{Proved from (F1)--(F3) by the direct band argument}{checked by GPT/Codex in \texttt{review-note-continuum/} (corollary correct); not otherwise reviewed; constants recomputed here}

\subsection{Theorem CP: one ray and weak monotonicity}
Let $t_*>0$, $\rho\ge1$, and let $3\le N_1<N_2<\cdots$ be integers with $N_{k+1}\le\rho N_k$; put $\beta_k=N_k/t_*$.

\begin{theorem}[Theorem CP]\label{thm:CP}
Assume \textup{(P3$^*$)}: there are $k_0$ and $\eta<1/160$ with $\delta(N_k^3;\beta_k)\le\eta$ for all $k\ge k_0$; and $(M_\delta)$: for $k>k_0$, $\delta(N_k^3;\cdot)$ is non-decreasing on $[\beta_{k-1},\beta_k]$. Then for every $\beta\ge\beta_{k_0}$:
\begin{enumerate}
\item[(i)] some $N=N_k$ has $N/\beta\in[t_*,\rho t_*)$ and $\Delta(N;\beta)\le8\eta<1/20$;
\item[(ii)] the transfer matrix has a volume-uniform gap with $m/g^2>0.306/(4\rho t_*)$;
\item[(iii)] every limit point of the cubes $2^iN$ has the area law with\\ $\sigma/g^4\ge\log(1/(103.2\eta))/(32\rho^2t_*^2)\ge0.0137/(\rho t_*)^2$.
\end{enumerate}
\end{theorem}
\status{\proved\ given the cited criteria (\texttt{continuum-push/} \S4.2; the constant $0.306$ rests on the row $\Delta\le1/20$ of the fixed-$\beta$ lemma, while the Lean file proves $0.018/(4\rho t_*)$ unconditionally on that row, see the paragraph on formalisation below); $(M_\delta)$ is a conjecture, equivalent where $P$ is differentiable to $e_N(\beta)\le e_\infty(\beta)$, since $d\delta/d\beta=3N^3(e_\infty-e_N)$}{\unrev\ in \texttt{continuum-push/}; the passage from the hypotheses to (i)--(iii) was re-derived by the GPT referee of \texttt{review-monotonicity-M/}, under the hypotheses of Theorem~CP$'$}

\begin{proof}[Sketch]
Use the seed directly at $\beta_{k_0}$ (with $k=k_0$); on each later window $\beta_{k-1}<\beta\le\beta_k$ apply (F1)--(F3) at the selected $N_k$. There $(M_\delta)$ and (P3$^*$) give $\delta(N_k^3;\beta)\le\eta$, hence $\Delta(N_k;\beta)\le8\eta<1/20$ by (F1), with $N_k/\beta\ge t_*$ and $N_k/\beta<N_k/\beta_{k-1}\le\rho t_*$ (the integers increase, so $\rho>1$). The statement is pointwise in $\beta$ and is not Corollary~\ref{cor:band}, which assumes (S) on a whole band.
\end{proof}

\subsection{Theorem CP$'$: a one-sided bound replaces monotonicity}
Here $e_N=1-F_N'/(3N^3)$ is the plaquette energy of the torus $N^3$, $e_\infty=1-P'/3$ (where $P$ is differentiable), $F_N$ is analytic and the finite convex pressure $P$ is locally absolutely continuous, so that $\delta(N^3;\cdot)$ is locally absolutely continuous and one integrates its almost-everywhere derivative at fixed $N_k$. Write $c_N(\beta)=\beta N^3(e_\infty-e_N)$, so that $d\delta/d\log\beta=3c_N$.

\begin{theorem}[Theorem CP$'$]\label{thm:CPp}
Keep the hypotheses of Theorem~\ref{thm:CP}, but replace $(M_\delta)$ by
\begin{itemize}
\item[$\bK$] there is a finite $K\ge0$ with $c_{N_k}(\beta)\ge-K$ for all $k>k_0$ and almost every $\beta\in[\beta_{k-1},\beta_k]$.
\end{itemize}
Then $\delta(N_k^3;\beta)\le\eta+3K\log(N_k/N_{k-1})\le\eta+3K\log\rho=:\eta'$ on $[\beta_{k-1},\beta_k]$, and if $\eta'<1/160$ then (i)--(iii) of Theorem~\ref{thm:CP} hold with $\eta'$ in place of $\eta$. For consecutive sides $N_k=k$ one has $\log(N_k/N_{k-1})\le1/(k-1)$: choose a tail node $N_*$ inside the seed tail with $3K/N_*<1/160-\eta$ and use $\eta'=\eta+3K/N_*$ on all subsequent windows, restarting from that node (so the margin is strict); the conclusion then holds for all $\beta$ beyond that node.
\end{theorem}
\status{\proved\ (\texttt{monotonicity-M/} \S2.1): integrate $d\delta/d\log\beta\ge-3K$ from $\beta$ to $\beta_k$ and use (P3$^*$) at the right node. The error does not accumulate along the ray, since each $\beta$ uses one cube and one integration}{\textbf{correct with corrections} (GPT-6, \texttt{review-monotonicity-M/}): the constant $K$ must be finite, uniform in all windows required, and an explicit margin and tail index are needed; $(B_0)$ is equivalent to $(M_\delta)$ on the windows, and the derivative at the single point $t_*$ does not suffice. The step from almost-everywhere to pointwise needs right-continuity at points with room to the right, and the right end of the window needs the appropriate convention or an extra hypothesis. The Lean proof uses a right-derivative comparison on the interior, with its pointwise hypothesis as specified in the formal statement; logical part verified in Lean~4 (\texttt{lean-pilot/} \S11, below)}

\paragraph{Minimal form.} Theorem~\ref{thm:CP} uses $(M_\delta)$ only through the sublevel statement ``if $\delta(N_k^3;\beta_k)\le\eta$ then $\delta(N_k^3;\beta)\le\eta$ on $[\beta_{k-1},\beta_k]$'', which holds when $\{\beta:\delta(N_k^3;\beta)\le\eta\}$ is an interval starting at $0$, since $\delta(N^3;0)=0$ (\proved, same folder and referee). The band form, Corollary~\ref{cor:band}, needs nothing of this kind: its price is that (S) must hold for every real $\beta$ in the band.

\paragraph{Formalisation in Lean~4.} Theorems CP and CP$'$ are formalised, in their \emph{logical part}, in \texttt{lean-pilot/} (\S11, files \texttt{ContinuumCP.lean} and \texttt{ContinuumGap.lean}, 14 December 2026, with the corrections of the referee of CP$'$ incorporated). \textbf{Status:} verified by Lean, no \texttt{sorry}; \texttt{\#print axioms} on 32 statements gives only \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}; no separate model referee of the Lean statements is recorded. What is proved there: the integration step of CP$'$ without Lebesgue integral (\texttt{step\_bound}); the covering of every $\beta\ge\beta_{k_0}$ by one window with $t_*\le N/\beta\le\rho t_*$; $(M_\delta)$, the sublevel form and $(B_K)$ versions (\texttt{CP\_monotone}, \texttt{CP\_sublevel}, \texttt{CPprime}, tail version, all integers with $3K\log((N+1)/N)\le3K/N$); the ``one cutoff decides'' variant (\texttt{one\_cutoff}); $\Delta\le8\delta$ in the model; the area-law seed with $x_0=8\eta'$ and the tension bound $\ge0.0137/(\rho t_*)^2$ (\texttt{CPprime\_gap\_area}). Two differences from the written statement must be kept in view. (a) The gap constant proved in Lean is $0.018/(4\rho t_*)$ (table row $\Delta\le0.055\Rightarrow n_0m>0.018$), or $0.70/(4\rho t_*)$ if $\eta'\le0.003875$; the constant $0.306/(4\rho t_*)$ of Theorem~\ref{thm:CP} is obtained only taking as a hypothesis the row $\Delta\le1/20\Rightarrow n_0m>0.306$ of the fixed-$\beta$ lemma, which is not formalised (\texttt{GapRow (1/20) 0.306}). (Lean verifies $0.018$ in the abstract model via the $0.055$ row, and $0.70$ via the $0.031$ row with the stronger seed; the $0.306$ conclusion uses the proved vertex-orbit row of the paper, which Lean takes as a hypothesis; the reported axiom audit is the one documented in \S11.) (b) $(B_K)$ is required at \emph{every} point of the window, with the right derivative of the pressure, not almost everywhere; for $P$ convex with continuous $P'_+$ and $e_N$ continuous the two forms coincide (by hand, not in Lean).

\noindent\textbf{What remains hypothesis in the Lean statements.} (i) (P3$^*$) itself, an open statement. (ii) $(B_K)$, $(M_\delta)$ or the sublevel form $(S_\eta)$, conjectures. (iii) The fields of the \texttt{Casimir} structure: $F_N$ differentiable with $F_N'=3N^3(1-e_N)$, $P$ continuous with right derivative $3(1-e_\infty)$, and $\delta=F_N-N^3P$ consistent with the model's $\delta$. (iv) The fields of the abstract models (\texttt{TransferModel}, \texttt{AreaModel}, \texttt{TwistModel}): finite dimension, reflection positivity, symmetry, $\ell^p$ monotonicity, linear lower bound, the facts S1--S3 and, for the area law, S4 and the limit point as in \S\S5, 8, 10 of the folder. (v) The scale $g^2=4/\beta$ is a definition. No Haar measure and no Gibbs limit is formalised, so Lean checks the implications, not the physics.

\subsection{Corollary K: confinement for free}
\begin{corollary}[Corollary K]\label{cor:K}
Let $\beta>0$ and $N\ge3$ with $\Delta(N;\beta)\le x_0\le1/20$, and $\ell=4N/\beta$. Every limit point $\nu$ of the periodic cubes of side $2^iN$ satisfies $\nu(W_{R\times T})\le e^{-\sigma RT}$ for all coordinate rectangles, with
\[
 \frac{\sigma\beta^2}{16}\ \ge\ \frac{\log\bigl(1/(12.9\,x_0)\bigr)}{2\ell^2}\ \ge\ \frac{0.2192}{\ell^2}.
\]
Hence if the seed holds with $\ell\le\Lambda$ at every large $\beta$ (as in Theorem~\ref{thm:CP}), then $\sigma/g^4\ge0.2192/\Lambda^2$ uniformly in $\beta$.
\end{corollary}
\status{\proved\ given Theorem~AL (\texttt{continuum-push/} \S3.1): $e(N)\le\Delta(N)\le x_0$, then (F3); exact coefficient $\log(1/(12.9x_0))/2\ge\log(200/129)/2\ge0.2192$ at $x_0=1/20$ (recomputed here)}{\unrev\ as a separate statement. The constant is weak: at $\ell=10$ it gives $\sigma/g^4\ge0.002192$; an indirect estimate of the physical tension, about $0.112$ in units of $g^4$, is taken from \texttt{fixed-box/} and was not reopened}

Corollary~K says that the seed gives confinement with a physical tension at no extra cost. It is a bound for lattice Wilson loops; it is not a proof of confinement in a limit theory.

\subsection{One cutoff decides}
Two forms must be kept apart. (a) For $x_j(t)=D_L(N_j,\beta_j)$ along $N_j=2L^j$, $\beta_j=N_j/t$, use its own nonnegative increment budget $E_J=\sum_{j\ge J}\varepsilon_j$ with $(x_{j+1}-x_j)_+\le\varepsilon_j$ (the form of $(\mathrm H^+)$ in \texttt{continuum-hplus/}: $\sum_j\sup_t(x_{j+1}-x_j)_+<\infty$). If $x_J+E_J<(L-1)^3/160$, the fixed-$\beta$ comparison $\delta\le D_L/(L-1)^3$ of (F1) gives (P3$^*$) at all subsequent nodes. (b) For $y_k=\delta(N_k^3;\beta_k)$ use the separate additive criterion $y_{k_1}+\sum_{k\ge k_1}\varepsilon_k<1/160$ with increments $y_{k+1}\le y_k+\varepsilon_k$, $\sum\varepsilon_k<\infty$ bounded for $y_k$ itself; the Lean lemma is of this form, not (a). To cover every large $\beta$ one needs, in addition, a window hypothesis with sufficient margin or a uniform cutoff budget over a full period $[t_1,Lt_1]$; a single ray gives only its nodes. A later certified cutoff is needed only if the available cutoffs cannot meet a proved budget. \textbf{Status:} \proved\ (\texttt{continuum-push/} \S4.2, \texttt{continuum-hplus/} \S1); \unrev\ for the first, \emph{correct} for the second (Claude Opus, \texttt{review-continuum-dic14/} \S4). This is the route of Section~\ref{sec:missing}(B). The nodal reductions of Section~\ref{sec:seed} do not by themselves replace (S).

\section{Reductions of the seed}\label{sec:seed}

The seed (S) is a statement about a ratio of partition functions at fixed physical size. This section lists five ways of replacing it by something easier or measurable. None proves (S).

\subsection{A short-trace criterion and the ceiling $2s$}\label{sec:L}
Let $n$ be even and let $T$ be the (positive) transfer matrix on the slice $2n\times2n$, $Z(u)=\operatorname{Tr}T^u$ for the torus of time length $u$, so that $Z(n)=Z_{n\times2n\times2n}$ and $e(n)=2\log Z(n)-\log Z(2n)$.

\begin{proposition}[Criterion K$\le1.79$]\label{prop:L}
If $Z(n/2)^4/Z(2n)\le1.79$, then $e(n)<0.05$.
\end{proposition}
\begin{proof}
Let $r_i=(\lambda_i/\lambda_0)^{n/2}\in[0,1]$ for the excited eigenvalues (with multiplicity), $R=\sum_{i>0}r_i$. Then $K:=Z(n/2)^4/Z(2n)=(1+R)^4/(1+\sum r_i^4)$ and $e(n)=2\log(1+\sum r_i^2)-\log(1+\sum r_i^4)\le2\log(1+R^2)\le2R^2$. Since $\sum r_i^4\le R$, $K\ge(1+R)^3$; $K\le1.79$ gives $R<0.22$ because $1.22^3>1.79$. Then $\sum r_i^4\le R^4<0.22^4$ and $(1+R)^4\le1.79(1+0.22^4)<1.158^4$, so $R<0.158$ and $e<2\cdot0.158^2<0.0500$ (more precisely $0.04993$).
\end{proof}
\status{\proved\ (\texttt{osare-astra-6/} \S2; the arithmetic was recomputed here)}{OSA6 is \unrev\ as a folder; the \emph{ceiling} (below) was rechecked by Claude Opus in \texttt{review-continuum-dic14/} \S7 (\proved\ for the exact $L$; $\numer$ for a measured $L$)}

With $L=\tfrac14\log K=\log Z(n/2)-\tfrac14\log Z(2n)$, the same variables give the \emph{ceiling} $e\le2s\le U(L)=2\log(1+a^2)$, where $s=\log(1+\sum r_i^2)$ and $a$ is the limit of the monotone iteration $a\leftarrow e^L(1+a^4)^{1/4}-1$ started from $a=e^{4L/3}-1$. The ceiling is proved for the exact $L$: for $L\le0.147$, $U(L)<0.05$ (for instance $U(0.147)<0.04965$, recomputed here; \texttt{review-continuum-dic14/} \S7). The point of the route is cost: $L$ is one integral in $\beta$ of $6n^3(P_{n/2}-P_{2n})$ over plaquette averages, with prefactor $6n^3$ instead of $24n^3$ for $e$ itself; the squared prefactor is $16$ times smaller, and the variance gain assumes comparable errors of the integrated plaquette contrasts. The criterion is quadratic in $R$.

\paragraph{Where the data stand.} The first run (\texttt{osare-astra-6/}, $\sigma_L\approx0.027$) gave $L=0.0904\pm0.0263$ at $n=4$, $\beta=2.4216$ and $L=0.0735\pm0.0278$ at $n=6$, $\beta=3.3579$ ($\ell_m=9$), hence the old $2\sigma$ ceilings, recomputed by the referee, $U(L+2\sigma)=0.0467$ and $0.0376$. The plan v2 (Section~\ref{sec:v2}, $\sigma_L\approx0.007$) \emph{supersedes} these numbers: at $\ell_m=9$ it finds $L=0.1270\pm0.0069$ at $n=4$, giving a ceiling $U(L+3\sigma+{\rm quad})=0.0504$, \emph{above} $0.05$ (below $0.0758$ only), and $L=0.0572\pm0.0075$ at $n=6$, ceiling $0.0140$. The old $n=4$ estimate is compatible with the plan v2 at about $1.4$ combined standard errors (compatibility, not a cause). The reconciliation of conventions (\texttt{review-continuum-dic14/} \S7) shows that the two measurements of $e$ in the project refer to boxes of different size ($e(l)$ at $l=n/2$ versus $l=n$) and are compatible.

\subsection{Two slices and mutual information}\label{sec:MI}
Let $l$ be even, take the torus $l\times2l\times2l$, let $X,Y$ be the spatial link configurations on the slices at times $0$ and $l/2$, $J$ their joint law, $\mu$ its marginal, $I_J=\mathrm{KL}(J\,\|\,\mu\otimes\mu)$ in nats. Then
\[
 e(l)\le2\log(1+r_l)\le2D_{1/2}(J\|\mu\otimes\mu)\le2I_J,
\]
so $I_J\le0.0375$ gives $e\le0.075$, hence a seed at factor $64$ in size (Section~\ref{sec:rank2}). \textbf{Status:} \proved\ (\texttt{osare-astra-5/} \S2). \textbf{Referee} (Claude Opus, \texttt{review-continuum-dic14/} \S\S1, 5): ``correct with corrections of scope, not of logic'', but \emph{correct and not useful in practice}. (a) In Gaussian models $I_J=e$ exactly, so the threshold $I_J\le0.0375$ is in practice as demanding as $e\lesssim0.0375$, stricter than the criterion $e\le0.05$ already available; the factor 2 is lost where it matters. (b) There is no reliable upper estimator of mutual information in $192$ ($l=4$) or $432$ ($l=6$) gauge-reduced degrees of freedom; variational bounds give lower bounds, the wrong direction for a sufficient criterion. (c) At $l=\beta=4$ the numerical proxy is $2L=0.088\pm0.057$, an upper bound on $e$ only for exact $L$, so $e$ may lie above $0.075$. Here $r_l=\sum_{i>0}(\lambda_i/\lambda_0)^l$. The referee recommends measuring $e$ (or $2\log(1+r_l)$) directly.

\subsection{Rank-two doubling and the threshold $0.0758$}\label{sec:rank2}
With $p_i=\lambda_i^s/\sum_j\lambda_j^s$ and $u=\sum p_i^2=e^{-D(s)}$ one has $1-e^{-D(2s)}\le(e^{D(s)}-1)^2/2$, with equality at rank two (\texttt{osare-astra-5/} \S1). Iterating through the three directional defects (weights $4,2,1$), $e(l)\le x$ implies $\exp\Delta_{ql}\le1.022$ and $\exp e(ql)\le1.01$ for
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
$x$ & $0.050$ & $0.069$ & $0.075$ & $0.0758$ & $0.07583$\\
$q$ & $4$ & $16$ & $64$ & $512$ & $4096$\\
\bottomrule
\end{tabular}
\end{center}
hence, after entering the invariant region, $\Delta(2^sql)\le0.022$ for all $s$ at the same $\beta$ (invariant rectangle and the telescope at fixed $\beta$), whence $\delta((ql)^3)\le0.022/7<1/160$: (P3$^*$) at size multiplied by $q$. There is no converse on the same nodes before and after $q$: a $\delta$-seed bounds $e$ only at the $\delta$-seed size, by $e\le\Delta\le8\delta<0.05$. The basin of the iteration ends at $x^*=0.0758333$ ($\numer$, referee): $0.07583$ is essentially the end of the method. \textbf{Status:} \proved\ (step inequality, nodal bounds); the table is \cert\ with directed rounding. \textbf{Review:} Claude Opus (\texttt{review-continuum-dic14/} \S1): step inequality and the three bounds rechecked by hand, table reproduced with an independent implementation (same factors $4,16,64,512,4096$), \emph{correct with corrections of scope}: (a) the physical size grows by $q$, so the criterion of Theorem~CP gives $m/g^2>0.306/(4\cdot4096\,t)$, $1024$ times weaker than at $q=4$; (b) condition $\mathrm{(K4)}$ below must be asked at that size.

\subsection{$\mathrm{(K4)}$ and zero-free regions}\label{sec:K4}
Let $S_n=\sum_p\tfrac12\tr U_p$ and $\kappa_4$ the fourth cumulant in the Wilson measure at the current $\beta$. Let $\beta_j=jh$, $l_j/\beta_j\to t$.

\begin{theorem}[Four points on the ray]\label{thm:4pt}
Assume $h>0$, integers $l_j\ge3$ eventually, $e(l_j;\beta_j)\le0.05$ for all large $j$ and, with $n_j=4\max_{|i-j|\le2}l_i$ (take $n=n_j$ throughout the window),
\[
 \mathrm{(K4)}\qquad h^4\bigl(8\kappa_4(S_n)-\kappa_4(S_{2n})\bigr)\le0.6\quad\text{on }[\beta_{j-1},\beta_{j+2}].
\]
Then for every large $\beta$ there is $n$ with $n/\beta\to4t$ and $\Delta_n<0.0430$ (the referee's bound with the exact Lagrange weight $9/8$ is $\Delta_n\le0.04010009$), hence $m/g^2>0.306/(20t)$.
\end{theorem}
\status{\proved\ given the seed, (K4), (F1), (F2) and the lemmas D1, D4 of \texttt{bh-foundation/} (\texttt{osare-astra-4/} \S1): Lagrange interpolation of $\Delta_n$ through four nodes, outer weights non-positive, remainder $\le(9/16)\cdot0.6/24$, and $F_n^{(4)}=\kappa_4(S_n)$}{\textbf{correct with editorial corrections} (Claude Opus, \texttt{review-osare-astra-4/}): rational arithmetic recomputed, $\le0.04299316<0.0430$ (margin $6.8\cdot10^{-6}$); the folder itself is \unrev}

The referee found three properties of (K4). (a) It does \emph{not} contain $(M_\delta)$: neither implies the other (examples); (K4) holds in the Gaussian model (\proved), in the $U(1)$ Villain photon for $\beta\gtrsim3.89$ and in $SU(2)$ in 2D (both $\numer$ checks, not proofs), where $(M_\delta)$ is false for Villain at large $t$ (Section~\ref{sec:villain}). These examples delimit the discriminatory power of regularity assumptions. (b) Hence \emph{all physical content stays in the seed on the ray}; (K4) is a regularity hypothesis that does not distinguish the models. (c) Its content is a UV regularity of the total fourth cumulant (coincident points at lattice scale, large fields), not an estimate of the connected two-point type.

\paragraph{Regions without zeros.} If $Z_m$ has no zeros in the complex disc of centre $\beta$ and radius $R=\beta^p$, $3/4<p<1$, for $m=n,2n$, then $F_m^{(4)}=o(1)$ and (K4) follows (\proved, \texttt{osare-astra-4/} \S1; \emph{correct}, referee). No such region is proved for the Wilson action. \texttt{osare-astra-5/} (iii) shows that a zero-free region of arbitrarily small exponent suffices if the order and the size are increased, and a version with $k$ nodes avoids (K4) altogether ($R=\beta^p$, $(k-1)p>2$); the referee confirms both as \proved\ \emph{with a warning}: the bound majorises $\kappa_4(S_n)$ and $\kappa_4(S_{2n})$ separately without the bulk cancellation (which in the Gaussian model reduces the combination to $-42N'_c/\beta^4$), so that at $q=4096$ one needs $\beta\gtrsim5\cdot10^{11}t^3$: the result is purely asymptotic. The gradient expansion beyond the Gaussian ``also $g^2$ is $O(V)$'' is only a power-counting sketch (\conj).

\section{Certified seeds at fixed physical size}\label{sec:cseed}

The reductions of Section~\ref{sec:seed} ask for $e(n)<0.05$ (or $<0.0758$) at points of the form $(n,\beta)$ with $n/\beta=t$. Three folders produced \emph{certified} values of $e(n;\beta)$ at isolated points, with the same method as the fixed-$\beta$ certificate of \cite{Francescato2026v2} (outward rounding in exact rationals). Inherited hypotheses, not re-verified: OSA7 at $n=2$ and OSA8 at $n=2,3$ inherit (I1)--(I3), (N1); OSA7 at $n=3$ inherits (H2)--(H5) and Lemma~M through the archived $1.70$ point, without interpolation in $\beta$; OSA8 at $n=4$ inherits (H2)--(H5), Lemma~M and the assembly of the FB points of \texttt{band-grid-2/}. Here $Z_{abc}$ is the ordinary partition function divided by $c_0^{3abc}$, $c_0=2I_1(\beta)/\beta$, $D(s;a,b)=2F_{sab}-F_{2s,a,b}$, $e(n)=D(n;2n,2n)$. \textbf{Every row is a single point.} All labels below are \cert, with the review status stated. The certified rows test the finite-size method in strong or intermediate coupling, where the calibrated scale makes small sizes uninformative for the asymptotics: they provide no evidence for the eventual seed at those $t$.

\subsection{Two sizes at $t=30/17$ (OSA7)}
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
$n$ & $\beta$ & $e(n)\le$ & margin on $0.05$\\
\midrule
$2$ & $17/15$ & $0.004200552666$ & $0.045799447334$\\
$3$ & $17/10$ & $0.042954394972$ & $0.007045605028$\\
\bottomrule
\end{tabular}
\end{center}
The $n=2$ row follows from $Z_{442}\le(U_0^2+U_1^2)/2$, $Z_{444}\ge\mu^4$ ($\mu$ a Rayleigh lower bound on the $4\times4$ slice). For $n=3$ a new deduction combines rank-two purity with monotonicity of norms ($F_{266}\le\tfrac94F_{244}$, $F_{466}\ge\tfrac9{16}F_{488}$), a bound $H$ for $\exp D(2;6,6)$ and $e(3)\le2\log(1+r^{3/2})$; the numerator is strengthened by $Z_{442}\le P_{442}+2O^2+Q^2$ (without the strengthening one gets $e(3)\le0.050576>0.05$, and the referee's alternative through the flux-free map gives $0.048028$). \textbf{Review} (Claude Opus, \texttt{review-seed-certified/}): $n=2$ \emph{correct}; $n=3$ \emph{correct with corrections of exposition, not of numbers}; kernels recomputed at $\beta=17/15$ coincide field by field; the exact-rational independent check holds and fails already with $e^*-2\cdot10^{-12}$ ($n=2$) and $e^*-10^{-9}$ ($n=3$), so the values are tight; the oscillation of the $n=3$ ceiling is an artefact of interpolated inputs. The referee also tested improved ceilings using $\max(Z^-,P^-)$ and found additional isolated points. The folder lists further rows (a point at $t=5/3$ and three at $\beta=1.69,1.71,1.75$ against the threshold $0.0758$) which the referee's verdict table does not cover. At $n=4$, $\beta=34/15$ (beyond $1.80$) no certificate exists: the scan of the nodes up to $1.80$ fails there, the ceiling exceeding $0.0758$ by $0.022$ at $1.80$, with no conclusion on the true value; the proposed route (a Taylor-truncated polynomial of degree $15$ on $8\times8\times T$ tori) is impracticable at the estimated cost.

\subsection{Three sizes on $t=5/2$ (OSA8)}
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
$t$ & $n$ & $\beta$ & $e(n)\le$ & margin on $0.05$\\
\midrule
$5/2$ & $2$ & $4/5$ & $0.000312237249$ & $0.049687762751$\\
$5/2$ & $3$ & $6/5$ & $0.001239469988$ & $0.048760530012$\\
$5/2$ & $4$ & $8/5$ & $0.001038289587$ \textit{(corrected)} & $0.048961710413$\\
$20/9$ & $2$ & $9/10$ & $0.000758946631$ & $0.049241053369$\\
$20/9$ & $3$ & $27/20$ & $0.004597196336$ & $0.045402803664$\\
$20/9$ & $4$ & $9/5$ & $0.012309597711$ \textit{(corrected)} & $0.037690402289$\\
\bottomrule
\end{tabular}
\end{center}
For $n=4$ a new neutral-sector reduction is used (flux-free map up to $C_1$, a twist bound $o$ and a log-convexity step). \textbf{Review} (Claude Opus, \texttt{review-seed-certified-t22/}): $n=2,3$ \emph{correct}, the four values tight against $10^{-9}$; $n=4$ \emph{correct with a correction}: the folder had divided the charged term by $L$ (a lower bound of $Z_{488}$) instead of $Y_4\ge L-2o^8$; the stated values $0.001038288543$ and $0.012307357429$ no longer follow, and the corrected ones above, rounded up to $10^{-12}$, are the ones that do; margins and conclusions unchanged. Opus rejects both multiplicative extrapolations. The folder's second part claimed a factor $M\approx739$ ($t=20/9$) and $8837$ ($t=5/2$) between the certified seed and the continuum, so that ``no combination suffices''. The referee finds this \emph{not credible and an artefact} (a quadratic fit undetermined by the data and extrapolated well beyond them where the $n=2,3$ data and strong coupling contradict it by orders of magnitude; the transfer of a twist free-energy shape to $e$; a multiplicative accounting that \texttt{one\_cutoff} does not require). In its spectral scenario ($\heur$, spectrum of the continuum from literature values) $e_\infty(5/2)\approx2.8\cdot10^{-6}$, the additive estimates are about $0.00105$ ($t=5/2$) and $0.0124$ ($t=20/9$), and the first $e$ increment can be negative. These are heuristic; the required bound concerns the sum of the positive increments in the chosen seed observable, with a rigorous margin, and small certified $e$ values alone do not control that sum (no UV theorem bounds $\sum_k\varepsilon_k^+$ from $\beta\approx1.6$). In the certification programme what is missing is not a smaller seed but a control of the increments along the ray starting in strong coupling ($\kappa_1/\beta_0\approx0.4$ at $\beta_0=1.6$).

\subsection{The tail to $\beta\approx1.807$ (OSA9)}
\texttt{tail-t25/} (not reviewed as a folder; refereed by Claude Opus in \texttt{review-tail-t25/}) bridges in $\beta$: for a box $Q$ and $B_Q=\sqrt{Z_Q(b+a)Z_Q(b-a)}/Z_Q(b)$ one has $F_Q(b+h)+F_Q(b-h)-2F_Q(b)\le2(h/a)^2(B_Q-1)$ for $|h|\le a$, hence $e(4;b+h)\le2e(4;b)+4(h/a)^2(B_{488}-1)$. The bridge is certified under the archived FB inputs, including the exploratory input at $1.85$, and the corrected OSA8 bound. With the points of \texttt{band-grid-2/} at $1.75,1.80,1.85$ and $e(4;1.8)\le0.012309597711$, $e(4)\le0.0615$ on $[1.6,1.80725]$; by a change of size (rank-two purity, $n/s$ real), $e(5)\le0.049740$ and $e(8)\le0.045669$ on the same band; the conditional $e(3)$ thresholds at $\beta=2,2.4,2.8,3.2$ are $0.067,0.064,0.058,0.051$ (for $n=5,6,7,8$) (no certificate there). \textbf{Review:} the arithmetic is \emph{correct}, all numbers reproduced in exact rationals by a different method (the numerical maximum $h$ is about $0.007266$, so the band is at the limit of the method; no new useful seed of this bridge is certified above $1.80725$). The referee insists on three points. (i) The net gain in $\beta$ with respect to \texttt{band-grid-2/} is $0.00725$: \textbf{no certified point of that bridge lies at $\beta>1.80725$} (isolated points at $\beta=1.81$ and $\beta=2$ were certified afterwards by a different method, Section~\ref{sec:osa10}). (ii) No new point lies on $t=5/2$; $e(5;\beta)$ with $\beta\le1.80725$ lies on rays $t=5/\beta\ge5/1.80725\approx2.7666$, in the first window of CP$'$ with $\rho=5/4$, so it gives the \emph{form of the conclusion} of CP$'$ there, not its hypothesis (P3$^*$); read after $q=4$ the $e(5)$ seeds give $\delta$-seeds at side $20$, or direct $e$-based area estimates at side $5$. (iii) Theorem~CP$'$ asks (P3$^*$) at all nodes $k\ge k_0$ of one ray, i.e.\ $\beta_k\to\infty$; every ray has finitely many certified nodes. The certified band is ``horizontal'' ($\delta_N\le(N/512)^3\cdot3.17\cdot10^{-26}$ for $N\ge512$ at every $\beta$ of the band), while CP$'$ needs the ``diagonal'' $\beta\propto N$; the points can only give an initial stretch ($k_0$, \texttt{one\_cutoff}). A further observation (\cert; derived by the tail referee from the same inherited inputs, without a separate review): at the node $(4;1.6)$, $\delta_4\le0.000567$, $\delta_5\le(5/4)^3\delta_4<1/160$, and $\delta(5^3;\beta)<1/160$ holds contiguously on $[1.60,1.72]$ (maximum $0.006118$).

\paragraph{The one-sided bound from the certified band is useless.} \texttt{tail-t25/} \S3 (confirmed correct by the referee, and \emph{correctly declared useless}) proves $(B_K)$ with $K=0.000167$ at $N=640$ (only for the band, horizontally), but at the original side $K=52.779$ at $N=5$; and on the whole of $[1.6,3]$, by conditioning a link and convexity, $K_N$ is $195$, $402$, $742$, $1184$ for $N=5,6,7,8$, against the requirement $K<(1/160-\eta)/(3\log(5/4))$ for $\rho=5/4$, which for $\eta=0$ is $K<1/(480\log(5/4))\approx0.00934$ (rounded; the effective bound is lower for $\eta>0$). The full-interval elementary bounds are rounded-up sufficient upper bounds, about $2.1\cdot10^4$ times the $\eta=0$ requirement already at $N=5$, far too large to close CP$'$. Convexity alone leaves the extensive variance uncancelled; no summable $\eta$ is proved for the doubling of $\beta$.

\subsection{The $3\times3$ slice and the node $\beta=2$ (OSA10)}\label{sec:osa10}
\texttt{seed-3x3/} (GPT Astra) extends the certificate to an odd slice ($3\times3$, gauge-invariant Peter--Weyl basis with a magnetic cut $N=10$--$11$, Temple and Rayleigh bounds, a bridge on the sectors, outward rounding), and a heavy tail job (48 jobs, $P=8$, $R=16$, $142177$ states with $E\le16$, run on the workstation) closes the node $\beta=2$. \textbf{Review} (Claude Opus, \texttt{review-seed-3x3/}, \S\S1--2, 6): the code is \emph{correct}; $e(3)$ at $\beta=1.5,1.8,1.81$ and $e(5)$ at $\beta=1.8,1.81$ are reproduced in exact rationals by a different method (and the rerun from scratch at $1.81$ gives identical JSON files). Certified values (\cert):
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
$\beta$ & $e(3)\le$ & $e(5)\le$ (change of size)\\
\midrule
$1.8$ & $0.045620049587$ & $0.023793927918$\\
$1.81$ & $0.050653566119$ & $0.028904251137$\\
$2$ & $0.055111183994$ \;($<0.067$) & $0.033876918202$ \;($<0.05$)\\
\bottomrule
\end{tabular}
\end{center}
The point $\beta=1.81$ exceeds the previous end $1.80725$ of the bridge by $0.00275$, with no interpolation in $\beta$, and covers nothing in between. The point $\beta=2$ gives $e(3;2)\le0.055111183994<0.067$, hence by the change of size of Section~\ref{sec:cseed} (OSA9, $s=3$, $n=5$) $e(5;2)\le0.033876918202<0.05$: it is the node $(5;2)$ of the ray $t_*=5/2$, \emph{the first certified node beyond $n=4$ on that ray and the first point beyond the wall $\beta\approx1.81$}. As a single point it says nothing about $(1.81,2)$. \textbf{The margins are thin.} The criterion needs a variance bound $V\le0.005563$ on both twist sectors; the certified values are $V\le0.005113921261$ and $0.004925809300$, i.e.\ a margin of $0.00045$ in $V$ and $0.0119$ in $e(3)$ against $0.067$. The shells contribute $0.003382$ ($E=10$), $0.001427$ ($E=12$), $0.000159$ ($E=14$), $0.000035$ ($E=16$) and the tail beyond $E=16$ at most $0.000111$ (floating-point recomputation by the referee, consistent with an earlier probe at $R=12$ and a sampled $E=14$ shell). The referee checked the provenance of the 48 jobs (the code hash of the jobs coincides with the code reviewed), the coverage (each orbit once, in its residue class), the merge (identical to the coordinator's files up to timings) and the whole arithmetic downstream, in exact rationals; \emph{he did not recheck the $31558$ rows one by one}, whose correctness rests on the reviewed code and on the consistency of the shells with the probe. Hypotheses as in Section~\ref{sec:cseed} (binary64 round-to-nearest, no BLAS, identities for the $6j/9j$ symbols), inherited and not re-verified. Like all points of this section it is a single point on a ray: for CP$'$ it does not change the open hypothesis (P3$^*$) along a ray with $\beta_k\to\infty$.

The later cell computation in \cite{Francescato2026new} gives
$e(3;\beta)\le0.055126704135$ throughout $[1.80,2]$ under its stated
certificate hypotheses. The bridge to $1.80725$, the pointwise ray
bounds and the cell computation use different observables or targets.
The later nodes $(6;2.4)$, $(7;2.8)$ and $(8;3.2)$ on this ray
remain outside these certificates.

\section{No-go results and controls}\label{sec:nogo}

\subsection{$SU(2)$ in 2D: complete to the continuum}\label{sec:toy}
\paragraph{Statement.} With $u_\nu=I_\nu(\beta)/I_1(\beta)$, the torus of $A$ plaquettes has $\delta_A=\log\sum_{\nu\ge1}u_\nu^A$ and $\langle W(C)\rangle=u_2^{A(C)}$. The Riccati equation for $r_n=I_{n+1}/I_n$, $r_n'=1-(2n+1)r_n/\beta-r_n^2$, gives $r_n<b_n(\beta)=\exp[-\operatorname{arsinh}((n+\tfrac12)/\beta)]$, so every $u_\nu$ is increasing and $(M_\delta)$ holds exactly. In 2D the plane Wilson loop equals $u_2^{A(C)}$ (the formula is for the plane in the thermodynamic limit); the character calculation gives the flux and tension limits. With $t_*=4$, $N_k=8,9,\dots$, $\beta_k=N_k^2/4$ and $\eta=1/100$ the seed holds from a numerical first-window check ($\delta\le0.0021<\eta$; numerical, not a rigorous bound), and the doubling $S_{4A}-1\le(S_A-1)^4$ propagates it. Result: a flux gap and a string tension in physical units, with $\sigma_{\rm phys}/g^2\to3/8$ and $m_{\rm flux}(L)\to3g^2L/8$ (\texttt{continuum-toy/} \S1). \textbf{Status:} \proved\ with a numerical seed. \textbf{Review} (Claude Opus, \texttt{review-continuum-dic14/} \S3): \emph{correct with minor corrections}: the physical size of the seed is $\le9/(2g)$ and not $3\sqrt2/g$, so the explicit constants are $\sigma/g^2\ge4\log99/81\approx0.227$ and $m_{\rm flux}(L)/g\ge2\log99/9$; qualitatively nothing changes. \textbf{Meaning:} the programme closes completely in a model where the seed is exact; the 2D theory has no local particle sector to compare with the 3D glueball.

\subsection{$U(1)$ Villain in 3D: the seed falls}\label{sec:villain}
Gross \cite{Gross1983} proves the massless fixed-charge Villain limit (Gaussian photon, no gap; abstract only read by the project); G\"opfert--Mack \cite{GoepfertMack} concern confinement at fixed coupling and a different, massive scaling limit with fixed Debye mass. \texttt{continuum-toy/} \S2 proves, in the Villain model, by the compact-to-Gaussian comparison at fixed $t$ on the tail (so that the obstruction holds asymptotically, not at every cutoff), from the exact toroidal formula $Z_G=(2\pi\beta)^{(V-1)/2}(V/\det'\mathcal L)^{1/2}\Theta(N/2\beta)^3$ and Poisson summation, that $\delta\ge1/20+4/550$ at bounded physical size: (P3$^*$) \emph{fails}. The referee verified the arithmetic (the decimal checks are numerical evaluations, not all outward-rounded bounds, and the numerical minimisation of $B$ is a separate check): $\min_tB(t)=0.226$ at $t\approx7.5\gg1/20$, $e^{24/5}=121.5>101$, $e^{44/7}=536.8<550$, $-4\log(1-e^{-2\pi})=0.007477>4/550$, and $B(20)-B(10)=0.3067>0$, so $(M_\delta)$ is also false globally. \textbf{Status:} \proved\ in the Villain model (the bound on $\Delta_3$ via (F1) is to be applied only with the fixed-coupling comparison); the (K4) observation concerns the photon model and is numerical; \emph{correct}, Claude Opus (\texttt{review-continuum-dic14/} \S3). Together with the fact that (K4) holds for this model (Section~\ref{sec:K4}), this shows that (S) is what separates $SU(2)$ from the photon, not the regularity hypotheses.

\subsection{Ising in 2D and the classical tools}\label{sec:ising}
On the periodic $N\times N$ Ising torus the analogue of $(M_\delta)$ fails in the ordered phase: $\delta(N,N;K)$ rises to a maximum slightly beyond the critical point and then descends toward $\log2$, with total drops $0.0077$ ($N=2$), $0.0020$ (4), $0.0007$ (8), $0.0005$ (16) (\numer, exact formula, floating point; \texttt{monotonicity-M/}). A rigorous version for $N=4$: the large-$K$ expansion gives $\delta=\log2+12q^8+O(q^{10})$ with $q=e^{-2K}$, hence $\partial_K\delta=-192q^8+O(q^{10})<0$ for large $K$ (\proved, referee). The model has Griffiths and FKG inequalities, convexity, reflection positivity and positive even-subgraph expansions. \textbf{Consequence} (\proved): the Ising example rules out a proof of $(M_\delta)$ from the listed common properties alone; it does not make the absence of a second phase necessary. The failure lies entirely in the part of $\delta$ averaged over twists, while the twist part is monotone by Griffiths comparison; for $SU(2)$ the monotonicity of the twist part concerns the sum, and a single $z_-$ applies only to one elementary twist; for the cubic $SU(2)$ twist average the relevant sum is $3r_1+3r_2+r_3$ (the equivalence with a single $z_-$ for the whole average, stated in the folder, is \emph{wrong}). A Griffiths-type inequality for it is not known for non-abelian groups (\conj). The minimal sublevel form of Theorem~CP survives the Ising counterexample because $\delta$ falls only after exceeding $\log2$ (grid evidence only, \numer; the universal statement is unproved). \textbf{Review:} GPT-6, \texttt{review-monotonicity-M/}: counterexample correct (\proved), Monte Carlo reproduced, with a ``serious gap'' on the statistics noted below (Section~\ref{sec:numM}).

\subsection{$(\mathrm{H}^+)$ in the Gaussian model and a counterexample}\label{sec:hplus}
For the massive Gaussian field at fixed physical mass $M$ on the torus $n^3$ one proves $(\mathrm{H}^+)$ with $\varepsilon_j=C/N_j$ (\proved; numerically the rate is $n^{-2}$: $n^2(x_n-X)=8.14,6.12,5.70,5.62$ for $n=4,8,16,32$, $X(1)=6.2131575901$). \textbf{Counterexample} (\proved): a local, reflection-positive Gaussian model with a cutoff-dependent mass $m(\beta)=1+\cos(\pi u)/(2+u)$, $u=\log_L(\beta/2)$, has $x_j\to X$ uniformly but with positive increments $\approx12/(j+2)$ at even $j$, whose sum diverges. It has stability, locality, reflection positivity and convexity in $\beta$. Therefore Gaussian locality, reflection positivity, stability and convexity alone do not imply (H$^+$); the counterexample does not identify a unique required UV input. The $SU(2)$ data are inconclusive ($\pm0.07$). Our comparison with Ba{\l}aban \cite{Balaban1985} and Chatterjee \cite{Chatterjee2018YMprob} follows the project reading in \texttt{continuum-hplus/} \S2 (indirect readings, not elevated to comparison theorems; we use no published quantitative two-torus remainder from those works), which is cautious: the estimates are $O(1)$ at fixed physical size, with a normalisation containing perturbative and Gaussian torus contributions, and no residue estimate for two 3D tori was found. \textbf{Review:} \emph{correct} (Claude Opus, \texttt{review-continuum-dic14/} \S4).

\subsection{Monotonicity at the two ends}\label{sec:cert}
Let $\delta_N'=3N^3(e_\infty-e_N)$ (the identity of Theorem~CP). \texttt{monotonicity-cert/} proves the following:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
$N$ & interval & enclosure & label\\
\midrule
$2$ & $[0,1/5000]$ & $\delta_2'/\beta^3\in[3/64,9/64]$ & \cert\\
$4$ & $[0,10^{-19}]$ & $\delta_4'/\beta^{15}\in[15/134217728,45/134217728]$ & \cert\\
\bottomrule
\end{tabular}
\end{center}
(read the entries at $\beta=0$ by continuous extension) and $\beta\delta_{N,\pm}'(\beta)\to1$ for every fixed $N\ge2$, so both one-sided derivatives are positive beyond a threshold not made explicit. The fixed-$N$ large-$\beta$ asymptotic is a detailed proof sketch (not a certificate), with the central triples and the pressure input not rechecked by Opus. \textbf{Review:} \emph{correct} (Claude Opus, \texttt{review-continuum-dic14/} \S2): reproduced byte for byte, constants recomputed in rationals, polymer count rechecked; the band $1/5000<\beta<$ asymptotic threshold, in particular $[0,10]$, is uncovered. So monotonicity is certified only at tiny $\beta$ and asymptotically; the window where the seed lives is exactly the uncovered one. The consistency check $\beta N^3(e_{12}-e_N)\to0.321$--$0.324$ against the $[D]$ limit $0.332$ and $0.321$ ($N=2,4$) is $\numer$.

\subsection{``Area law plus gap at fixed $\beta$ do not give $\mathrm{P3}$''}\label{sec:noarea}
\texttt{continuum-push/} \S3.2 argues, \unrev, that the certified confinement at $\beta\le1.80$ gives no grip on the continuum:
\begin{enumerate}
\item the proved step is ``small twist weight $\Rightarrow$ area law'' \cite{TomboulisYaffe1985}; $\mathrm{P3}$ needs the converse, smallness of the weight $z_-$ of the \emph{whole} odd electric flux sector of a finite box, and no inequality $z_-\le f(\text{Wilson loop})$ is known (\conj);
\item at $\beta\le1.80$ one has more than the area law (decay of twists), but at fixed $\beta$ and very large size, not at fixed size and $\beta\to\infty$;
\item doubling, Lemma~A and vortex tubes compare boxes at the \emph{same} $\beta$; going up in $\beta$ means comparing $(N,\beta)$ with $(LN,L\beta)$, which is $(\mathrm{H})$;
\item control: $U(1)$ in 3D has an area law (and a mass) at every $\beta$ but $\sigma/g^4\to0$, so ``area law and gap at every fixed $\beta$'' cannot imply $\mathrm{P3}$; $SU(2)$ at $\beta\le1.80$ is, as far as theorems go, in the position of $U(1)$ at every $\beta$ (the facts on $U(1)$ are \asserted\ via \texttt{nucleus-twist/}, from memory there);
\item what would suffice, a non-degenerate lower bound for $\sigma_t(\beta)\beta^2$ with $\sigma_t$ the area rate of twists, would provide further input: the folder argues, by Corollary~K and \texttt{bh-foundation/}, that it is equivalent up to constants to the $U$-part of the seed (an argument not reviewed, and not established here). A consistency check with the indirect value $\sigma/g^4\approx0.112$ puts the $U$ threshold at $\ell\approx7.2$--$8.4$ ($\heur$). Fixed-$\beta$ area bounds do not supply a uniform seed in this argument.
\end{enumerate}
This is an obstruction argument, not a theorem; its parts 1 and 3 are structural.

\section{Numerical evidence}\label{sec:num}

All numbers in this section are floating point or Monte Carlo ($\numer$) or models ($\heur$); none is a certificate. The folders \texttt{coverage-map/} (Sections~4--7, Claude Sonnet 5.5, 11--14 December) are \unrev\ in these sections; the earlier sections of that folder were refereed as a ``map of scenarios'' by GPT (\texttt{review-coverage-map/}: correct with corrections; all eight outputs regenerated byte for byte). We use $\ell_m=3.972\,t(1+0.9/\beta)$, $t=n/\beta$, as an empirical calibration; $\ell_m=8$ corresponds to $\ell=4n/\beta\approx6$--$7$.

\subsection{Quantities}
Twist-sector defects $\delta_{G1},\dots,\delta_{G4}$ on tori of side $n$ and $2n$ (G1: $n^3$; G2: $2n\times n\times n$, mode 1; G3: same torus, mode 2; G4: $2n\times2n\times n$) are obtained by Monte Carlo quadrature in the coupling. A weighted sum $W=\sum_iw_i(-\log p_{0,i})$ with weights $(8,4,2)$ bounds the twist budget $U$, where $W\le0.0459$ is a sufficient budget check with the required upper bounds (\texttt{review-coverage-map/}, item 1), not a necessary condition; the neutral budget $N$ asks for a gap on neutral states. The map in \texttt{coverage-map/} measures how these budgets behave as $n$ grows.

\subsection{$\delta_{G2}$ shows no sustained growth from $n=4$ to $12$}
\begin{center}
\footnotesize
\begin{tabular}{@{}lcccc@{}}
\toprule
$n$ & $4$ & $6$ & $8$ & $12$\\
\midrule
$\delta_{G2}(\ell_m=8)$ & $0.00749\pm0.00025$ & $0.00573\pm0.00028$ & $0.00678\pm0.00100$ & $0.00724\pm0.00107$\\
\bottomrule
\end{tabular}
\end{center}
(Section~7 of \texttt{coverage-map/}, all chains of $n=12$ summed; the value $0.0035\pm0.0029$ of Section~5 used a single chain). Then $\delta_{12}/\delta_8=1.07\pm0.20$ and the effective rescaling of $\ell_m$ is $\kappa(4\to12)=1.003\,[0.990;1.017]$, $\kappa(8\to12)=0.986$: no sustained growth with $n$, with a resolved dip at $n=6$ on the reported errors ($-24\%$ from $n=4$); $n=8$ and $12$ are compatible with a constant and with a slow decline (errors $15$--$30\%$). This is \numer, and ``flat'' is not statistical equality: a constant over $n=4$--$12$ has $\chi^2=22.9/3$ ($n=6$ lies $4.7\sigma$ below $n=4$), a constant over $n=6,8,12$ has $\chi^2=2.7/2$; the statement is ``no growth with $n$'', not ``independent of $n$''. At $\ell_m=9$ the complete $n=12$ run of 17 December (Section~8 of \texttt{coverage-map/}, not reviewed) gives $\delta_{G2}=0.00096\pm0.00117$, compatible with $0$, with $n=4$ ($0.00174\pm0.00024$) and with $n=6$ ($0.00047\pm0.00027$): at that error the trend at $\ell_m=9$ is not resolved (a growth up to about $\times1.7$ from $n=4$ to $12$ is not excluded at $95\%$).

\subsection{The edge of the budget $U$}
The $\ell_m$ at which $W$ crosses $0.0459$, with G1--G4 and the double twist measured, is $8.06$ ($n=4$), $7.79$ (6), $8.17$ (8) (\numer; statistical errors $0.04$--$0.1$). At $n=12$ only $\ell_m=8$ is measured; the edge is an extrapolation, $\approx7.7$ (range $7.66$--$8.05$, \heur), with a scenario dispersion $\pm0.35$ larger than the statistical bars; the budget edge and its drift at $n=12$ depend on the unmeasured sectors G4, G1d, G2d and are scenario estimates. Drift of the edge per doubling: $4\to8$ gives $+0.11\pm0.17$; $6\to12$ gives $-0.07\pm0.20$ (scenario G4 $=0$) or $+0.24\pm0.14$ (pessimistic): the criterion ``drift $<0.3$ per doubling'' is a scenario, met at $1\sigma$ in some of them, not a test passed at a uniform level, and not independently verifiable at $n=12$. The complete $n=12$ run at $\ell_m=9$ adds a measured upper limit: there $W\le0.031$ at the $97.7$th percentile, below $0.0459$, so at $n=12$ too the edge lies below $\ell_m=9$ (\numer); the value $7.7$ remains a scenario estimate.

\subsection{The Astra criterion at $\ell_m=9$}
\texttt{osare-astra-2/} (criterion P3) asks that $U(g)=-2\log(1-Y/2)+\sum_iw_i\log(1+A_ie^{-g/2})\le0.05$ with $A_i$ from half-time traces, $Y$ from twists, and $g$ a common lower bound of $nE_j$ on excited neutral states. Measured data give, at $\ell_m=9$: $U=0.018$ ($+2\sigma$: $0.030$) at $n=4$ and $0.021$ ($0.033$) at $n=6$, with margin $+1.35$ and $+3.3$ in $g$ on the next lemma; at $\ell_m=10,11$ ($n=4,6$) also satisfied. At $\ell_m=8$: $n=6$ satisfied ($0.029$, $+2\sigma$: $0.044$); $n=4$ \emph{not} ($Y=0.043$ exhausts the budget: $U=0.0545$); $n=8,12$ not evaluable. The bottleneck at $\ell_m=8$ is the twist budget, not the gap. \textbf{Caveats} (as recorded in the folder): $g$ must be a lower bound of \emph{all} neutral excited states, but the $0^{++*}$, $2^\pm$, $0^{--}$ are not measured; some $E_G$ are two-point fits (upper bounds of $E_0$, not lower bounds); the completeness test of the state count failed ($n_S(n/2)$ measured is $1.6$--$4\times$ the model); systematics of the spline and correlations are not controlled. The plug-in estimates are numerical scenarios for the Astra criterion, with no validated lower bound on the full neutral spectrum. The $L$ values used there are those of the first run; at $n=4$, $\ell_m=9$ the plan v2 raises $L$ from $0.090$ to $0.127$ (Section~\ref{sec:v2}), so the $n=4$ margin quoted for the Astra criterion at $\ell_m=9$ is superseded and was not recomputed here. It is a numerical satisfaction of the criterion at $n=6$ (and, with this reservation, $n=4$), not a verification of the true neutral gap.

\subsection{The G3/G4 anomaly is undecided}
Earlier measurements at $\sigma\approx2\cdot10^{-3}$ had $\delta_{G3},\delta_{G4}$ of either sign and of the order $0.003$--$0.004$, inflating $W$ by $0.005$--$0.01$. A run at $n=4$, $\ell_m=10$ ($33$ nodes, $\sigma\approx2.2\cdot10^{-4}$) gives $\delta_{G3}=-0.00035\pm0.00022$ ($-1.6\sigma$), $\delta_{G4}=-0.00002\pm0.00023$ ($-0.1\sigma$) while the control $\delta_{G2}=+0.00070\pm0.00027$ is seen at $2.6\sigma$. Upper limits at $95\%$ (flat prior truncated at zero): $2.6\cdot10^{-4}$ and $4.4\cdot10^{-4}$, i.e.\ $\delta_{G3}/\delta_{G2}\le0.37$, $\delta_{G4}/\delta_{G2}\le0.63$, ratios that divide by the central $\delta_{G2}$ and are not joint limits; all earlier values pooled have $\chi^2=9.6$ on 7 degrees of freedom ($p=0.21$). \numer: at $n=4$, $\ell_m=10$ the G3/G4 anomaly is unconfirmed (the data are compatible with noise, which the data do not prove); the test is not at $\ell_m=8$ and the relative bound is weak. Version~1 of this note concluded that the anomaly was not confirmed; with more data this is downgraded to \emph{undecided}. Pooling all $23$ values of $\delta_{G3},\delta_{G4}$ at $\sigma\approx2\cdot10^{-3}$ and $\ell_m\ge8$ ($n=4,6,8,12$, including the complete $n=12$ run at $\ell_m=9$) gives a weighted mean $+0.00105\pm0.00037$ and $\chi^2=41.6$ on $23$ degrees of freedom against zero ($p\approx0.01$): a constant value $0.003$ is excluded ($z=-5$), but overdispersion or a small heterogeneous $\delta\sim10^{-3}$ is not, and at $n=12$ the errors ($\sigma\approx2.4\cdot10^{-3}$) have no power at the level $0.003$ (\numer, not reviewed; the $p$-values are not corrected for multiple comparisons). Only the run at $n=4$, $\ell_m=10$ resolves zero with precision, and it is not at the same $(n,\ell_m)$.

\subsection{Monotonicity of the plaquette energy}\label{sec:numM}
For $(M)$-type monotonicity in $3D$, \texttt{continuum-push/} (132 comparisons, $12$ values of $\beta\in[0.5,14]$, $N=2$--$12$) found no violation beyond noise ($\min=-2.2\sigma$) but no signal in the window $t\ge1.6$ for $N\ge6$. \texttt{monotonicity-M/} improved the errors tenfold: at $t=1.6$ the measured surrogate contrasts $e_{\rm ref}-e_N$ are positive at $10.2$ ($N=4$) and $6.9$ ($N=6$) standard errors, and the signs of $e_\infty-e_N$ remain unverified; for $t\ge1.8$ the statistics are between $-1.7\sigma$ and $+1.8\sigma$. The values $0.00150$ ($N=4$) and $0.00659$ ($N=6$) are grid-based estimates of the negative variation of $\delta$ over the window, using marginal $2\sigma$ bands and an interpolation assumption; neither gives a verified CP$'$ margin against $1/160=0.00625$. \textbf{Review} (GPT-6): the contrasts are reproduced, but with a ``serious gap'': no control of the bias of the reference $e_{\rm ref}$ for $e_\infty$ (the physical contrast is $d-b$, and a positive bias of $68.7\cdot10^{-6}$ or $36.4\cdot10^{-6}$ cancels the central values), no study of thermalisation bias (all chains start ordered, discard $2\cdot10^4$ sweeps), and the marginal $2\sigma$ do not give simultaneous coverage. No $N$ provides a verified CP$'$ margin.

\subsection{The plan v2: the numerical value of the seed}\label{sec:v2}
The referee of \texttt{review-continuum-dic14/} (\S7) recommended replacing the direct plan of \texttt{osare-astra-6/} (166 core-hours) by $592$ jobs ($\approx50$ core-hours): the $L$-route with $\sigma_L\approx0.007$ on the tori $(2n)^2\times(n/2)$ and $(2n)^3$ for $n=4,6$, plus the direct measurement of $e$ at $n=4$. The run is complete (592 of 592 jobs). The analysis (\texttt{seed-v2-analysis/}, \unrev\ as a folder) was refereed by Claude Opus (\texttt{review-seed-v2/}), who reproduced all eight numerical threshold verdicts, also with more prudent errors and quadratures (block bootstrap, chain bootstrap, six interpolation methods, halved nodes; no residual autocorrelation; $\chi^2$ between chains $469.9/444$, $p=0.19$). The ceiling is $U(L+3\sigma+|{\rm quad}|)$ and, for $n=4$, the direct $e+3\sigma+|{\rm quad}|$; ceilings printed to the nearest digit are estimates, not outward-rounded bounds. A $k\sigma$ margin is the distance from the central estimate to the decision threshold in declared $\sigma$ after charging the quadrature, not a simultaneous significance level.
\begin{center}
\footnotesize
\begin{tabular}{@{}l>{\raggedright}p{2.0cm}>{\raggedright}p{2.4cm}>{\raggedright}p{3.9cm}>{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
$n$ & $\ell_m$ ($\beta$) & $L\pm\sigma_L$ & ceiling $U(L{+}3\sigma{+}{\rm quad})$ & verdict (referee)\\
\midrule
$4$ & $8$ ($2.6585$) & $0.2171\pm0.0074$ & $0.1446$ (via $L$ undecided); direct $0.0579$ (prudent $0.0588$) & $e<0.0758$, direct route only, margin $4.2\sigma$, with reservations\\
$4$ & $9$ ($2.4216$) & $0.1270\pm0.0069$ & $0.0504$; direct $0.0505$ & $e<0.0758$, two routes agree ($4.8\sigma$, $7.5\sigma$); \emph{not} $<0.05$\\
$4$ & $10$ ($2.2301$) & $0.0836\pm0.0066$ & $0.0236$; direct $0.0416$ & $e<0.05$ at $3\sigma$ ($9.7\sigma$ via $L$; $3.6\sigma$ direct)\\
$4$ & $11$ ($2.0719$) & $0.0607\pm0.0063$ & $0.0137$; direct $0.0351$ & $e<0.05$ at $3\sigma$ ($13.8\sigma$; $4.2\sigma$)\\
$6$ & $8$ ($3.7032$) & $0.1084\pm0.0078$ & $0.0405$ (prudent $0.0410$) & $e<0.05$ at $3\sigma$, one route, margin $4.8\sigma$, with reservations\\
$6$ & $9$ ($3.3579$) & $0.0572\pm0.0075$ & $0.0140$ (prudent $0.0155$) & $e<0.05$, $12\sigma$\\
$6$ & $10$ ($3.0798$) & $0.0364\pm0.0071$ & $0.0072$ (prudent $0.0087$) & $e<0.05$, $15.5\sigma$\\
$6$ & $11$ ($2.8507$) & $0.0217\pm0.0068$ & $0.0038$ (prudent $0.0046$) & $e<0.05$, $18\sigma$\\
\bottomrule
\end{tabular}
\end{center}
The direct values of $e$ at $n=4$ are $0.0135\pm0.0147$, $0.0091\pm0.0138$, $0.0020\pm0.0130$, $-0.0022\pm0.0124$ for $\ell_m=8,\dots,11$ (consistent with $0\le e\le U(L)$). All cells are \numer\ outcomes, and no residual autocorrelation was detected at the resolution tested. The referee's reservations are the following.
\begin{enumerate}
\item The thresholds are conditional. $e(l)\le0.05$ gives $q=4$; $e(l)\le0.0758$ gives $q=512$ (not $4096$, which is for $0.07583$). In both cases (P3$^*$) follows only \emph{at the nodes}, at size $q\,l$, and only if $e(l_j;\beta_j)\le x$ holds eventually along the whole ray with $l_j=t\beta_j$ integer; between nodes one needs $\mathrm{(K4)}$ at scale $q\,l$ or $(B_K)$. The plan measures \emph{one} $\beta$ per ray and per $n$: it verifies the value of the seed, not the hypotheses ``eventually'' and $\mathrm{(K4)}/(B_K)$. The correct label of the verdicts is ``numerical value of the seed below threshold'', not ``certified seed''.
\item The seed $e(n)$ enters Theorem~CP$'$ only through Section~\ref{sec:rank2}: $e(n)\le x\Rightarrow\delta((qn)^3)\le0.022/7<1/160$ at the nodes, so that $t_*=q\,t$ and the gap constant weakens by the factor $q$. Rows with equal $\ell_m$ and different $n$ are not on the same ray of CP$'$ (at $\ell_m=8$, $t=1.505$ for $n=4$ and $1.620$ for $n=6$).
\item \textbf{From $n=4$ to $n=6$, $L$ decreases on refining.} At fixed nominal $t=1.6,\dots,2.6$ one finds $L(6)-L(4)=-0.032,\dots,-0.012$ ($z=-3.0,\dots,-1.5$); at fixed $\ell_m=8,\dots,12$, $-0.109,\dots,-0.030$ ($z$ up to $-10$). The route-B expectation (Section~\ref{sec:uvpert}) is positive. The referee notes that the $n=4$ torus has extent $2$ in the shortened direction, probably dominated by strong coupling, and that this matches the ``first negative increment'' of \texttt{review-seed-certified-t22/} \S2.4. The factors $\times12$, $\times6$ of route~B come from $\delta_{G2}$ at $\ell_m=8$ and \emph{are not supported by these data for $L$}.
\item \textbf{Seed of the continuum on the ray of each point} (\heur; models M0--M3 of the referee, which are extrapolation scenarios and not confidence intervals; ceiling at $3\sigma$): the referee identifies $n=6$, $\ell_m=11$ ($t\approx2.1$) as convincingly below $0.05$ across its scenarios, with estimates up to about $0.025$; $n=6$, $\ell_m=10$ ($t\approx1.95$) is borderline, at $0.041$--$0.043$ in the pessimistic models (the source's own table has this tension). For $t\lesssim1.8$ ($\ell_m\le9$ at $n=6$, $\ell_m\le10$ at $n=4$) the seed of the continuum is \emph{not determined}: the models range from $0.01$--$0.04$ (trend of the data) to $0.08$--$0.7$ (multiplicative route~B); the spread is at least a factor ten across plausible extrapolations, not a statistical confidence interval, with the sign of the drift in question. None of these rows tests the eventual ray seed or the needed window bounds. The spectral glueball model of \texttt{review-seed-certified-t22/} \S2.4 puts $e_\infty=0.05$ near $t\approx1.2$ ($\heur$, not rechecked).
\end{enumerate}
\paragraph{The data for $n=8$ (not reviewed).} The run for $n=8$ is complete (344 of 344 jobs; $L$-route on the tori $16\times16\times4$ and $16^3$, chains 71--74, factor $6n^3$, same spline and thresholds as for $n=4,6$; \texttt{seed-n8/out\_final.txt}). Everything below is \numer\ and \unrev: no referee has read the $n=8$ analysis. Eight rays, ordered by $t$ ($\ell_m$ and $\beta$ at $n=8$; $U^+=U(L(8)+3\sigma+q)$; verdict $<0.05$ means $e<0.05$ at $3\sigma$):
\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}rrrcccccl@{}}
\toprule
$t$ & $\ell_m$ & $\beta_8$ & $L(4)\pm\sigma$ & $L(6)\pm\sigma$ & $L(8)\pm\sigma$ & $U^+$ & pred.\ $L(8)$ [band] & verdict\\
\midrule
$1.5046$ & $7.0$ & $5.317$ & $0.2171\pm0.0074$ & n/a & $0.2455\pm0.0078$ & $0.1859$ & $0.300\ [0.151,0.359]$ & undecided\\
$1.6202$ & $7.6$ & $4.938$ & $0.1410\pm0.0070$ & $0.1084\pm0.0078$ & $0.1212\pm0.0076$ & $0.0476$ & $0.146\ [0.100,0.184]$ & $<0.05$\\
$1.6518$ & $7.8$ & $4.843$ & $0.1270\pm0.0069$ & $0.0945\pm0.0078$ & $0.1000\pm0.0076$ & $0.0340$ & $0.129\ [0.089,0.154]$ & $<0.05$\\
$1.7868$ & $8.5$ & $4.477$ & $0.0851\pm0.0066$ & $0.0572\pm0.0075$ & $0.0480\pm0.0074$ & $0.0105$ & $0.077\ [0.039,0.103]$ & $<0.05$\\
$1.7936$ & $8.6$ & $4.460$ & $0.0836\pm0.0066$ & $0.0562\pm0.0075$ & $0.0462\pm0.0074$ & $0.0100$ & $0.074\ [0.037,0.101]$ & $<0.05$\\
$1.9306$ & $9.3$ & $4.144$ & $0.0607\pm0.0063$ & $0.0382\pm0.0071$ & $0.0248\pm0.0072$ & $0.0046$ & $0.041\ [0.018,0.055]$ & $<0.05$\\
$1.9482$ & $9.4$ & $4.106$ & $0.0584\pm0.0062$ & $0.0364\pm0.0071$ & $0.0235\pm0.0072$ & $0.0043$ & $0.038\ [0.016,0.050]$ & $<0.05$\\
$2.1047$ & $10.3$ & $3.801$ & $0.0417\pm0.0060$ & $0.0217\pm0.0068$ & $0.0130\pm0.0070$ & $0.0024$ & $0.019\ [0.008,0.022]$ & $<0.05$\\
\bottomrule
\end{tabular}
\end{center}
The seed (the ceiling on $e$ via the $L$-route) is below $0.05$ at $3\sigma$ on seven rays out of eight; at $t=1.5046$ it is undecided (ceiling $0.186$). The ceilings are printed to the nearest digit and are estimates, not outward-rounded bounds; the verdicts have the status and the reservations of Section~\ref{sec:v2} (conditional thresholds, one $\beta$ per ray and per $n$).

\emph{Comparison with the pre-registered prediction} of \texttt{sign-of-L/} (file \texttt{prediction\_n8.json}, sha256 \texttt{ac6ae5fb2a4eaeec\allowbreak 351aa02a3fb4b159\allowbreak ed8cf3ea853dde1b\allowbreak 55c79eb6a62f265b}, checked by the analysis script; written at 15:45 on 14 December, before the $n=8$ data existed; Claude Fable~5.2, \unrev). (i) All eight measured values of $L(8)$ fall inside the predicted bands. (ii) The falsification criterion fixed in advance (the model is falsified if $L(8)\le L(6)-0.015$ at the central values on all rays with $t\le1.8$) is \emph{not satisfied} at $t=1.62,1.65,1.79,1.79$ ($L(8)-(L(6)-0.015)=+0.028,+0.020,+0.006,+0.005$; the ray $t=1.5046$ has no $L(6)$ and is not evaluable); the model is therefore not falsified, although the margin is small at $t\approx1.79$ and the criterion is not met at $3\sigma$ robustness either way. (iii) The sign of the trend from $n=6$ to $n=8$ \emph{depends on $t$}. At $t=1.62$ and $1.65$ $L$ rises as predicted ($L(8)-L(6)=+0.013\pm0.011$ and $+0.005\pm0.011$, smaller than the predicted $+0.037$ and $+0.035$), so that the drop from $n=4$ to $6$ was a transient there; at $t\ge1.79$ $L$ keeps \emph{falling} ($-0.009$ at $t=1.79$, $-0.013$ at $t=1.93,1.95$, $-0.009$ at $t=2.10$, each within about $1\sigma$), more than the central values predicted ($\approx+0.02$ at $t=1.79$, $\approx0$ at $t\approx1.93$), though inside the bands. Statistically the differences are of the order of the errors, so the data neither establish nor exclude a minimum of $L(n;t)$ at $n\approx6$ for every $t$. The mechanism behind the prediction (\texttt{sign-of-L/}, \unrev, \heur) is that $L$ is a thermal sum $L=\log(1+a_{n/2})-\tfrac14\log(1+a_{2n})$ over $N_t=n/2$ transfer steps of the slice $(2n)^2$, made of two pieces of opposite sign under refinement: a \emph{glueball gas}, extensive in the area of the slice, which decreases on refining (a lattice-thermodynamics artefact $O(1/N_t^2)$), and \emph{electric-flux states} (the torelon and its excitations), not extensive, which increase on refining (the $O(a)$ scale shift of Section~\ref{sec:uvpert}); the data are compatible with this picture at $t\le1.65$ and show a stronger decrease than predicted at larger $t$.

\emph{Meaning for the programme.} This is numerical evidence that at large physical size ($t\ge1.8$) the seed stays far below the threshold up to $n=8$ (ceilings $0.002$--$0.010$ against $0.05$). It is not a proof, it is one $\beta$ per ray, it says nothing for $n>8$, and it does not resolve the induction rule or the no-go of Section~\ref{sec:rule}.

The plan v2 is not a certificate and gives no uniformity in $n$. Not verified by the referee of the plan v2: the Monte Carlo C code beyond the small-$\beta$ convention, the generator beyond $\chi^2$ and autocorrelation tests, (K4) and $(B_K)$.

\section{Route B: a perturbative analysis of the increments}\label{sec:uvpert}

\textbf{Status: \unrev.} The folder \texttt{uv-perturbative/} (Claude Opus~5.5, 14 December 2026) is not reviewed; its claims are \heur\ or \conj\ unless stated, and the new data of \texttt{review-seed-v2/} contradict one of its signs.

\paragraph{Claim.} Along a ray $N_j=2^jN_0$, $\beta_j=N_j/t$, put $\varepsilon_j=X(N_{j+1};\beta_{j+1})-X(N_j;\beta_j)$ for $X$ among $e$, $L$, $\delta_G$, $D_2$, $\delta$ (the form needed by ``one cutoff decides''). In three dimensions the only $O(a)$ effect on a torus is the finite renormalisation of the coupling, $\beta\to\beta-\kappa_1$, with $\kappa_1=0.633383$ for $SU(2)$ (the one-loop matching input is Moore \cite{Moore1997}, Eq.~(25), as used in the unreviewed project calculation; the formula reproduces the values (80), (88), (94) of that work to four digits). The extensive parts cancel exactly in $e,\delta,L,D_L$ at equal $\beta$ and volume (\proved). Under Symanzik's effective theory (assumed, \conj\ non-perturbatively) one gets $X(n;\beta)=X_\infty(t_{\rm eff})+O(a^2)$ with $t_{\rm eff}=n/(\beta-\kappa_1)$ and
\[
 \varepsilon_j=C(t)\,g_j^2+O(g_j^4)+O(N_j^{-2}),\qquad C(t)=\tfrac{\kappa_1}8\,t\,|X_\infty'(t)|,\qquad g_j^2=4/\beta_j .
\]
The coefficient is positive if $X_\infty$ decreases in $t$ (the defect grows on refining, the continuum is approached from below), and $\sum_{j\ge J}\varepsilon_j\approx2\varepsilon_J$. Convexity and decrease bound the model shift alone ($\le\kappa_1t|X_\infty'|/(\beta_J-\kappa_1)$); an explicit summable remainder, with accounting of the positive variation, is needed for an upper bound on the positive increments. This is the quantitative $(\mathrm H^+)$ with summable errors that route~B (Section~\ref{sec:missing}) needs, \emph{conditional on Symanzik's theory and on a dominating remainder}. An exact check in $SU(2)$ in 2D confirms the mechanism at $10^{-4}$ ($\kappa_{2D}=\tfrac12$), and the folder fits $\kappa$ from the $n$-dependence of $\delta_{G2}$ at fixed nominal $t$: $0.638\,[0.630;0.645]$ against $0.633$, but with $\chi^2/{\rm dof}=3$--$11$, so the bars are statistical only and $\kappa_{\rm eff}\in[0.3,1.0]$ depends on the model; $\kappa=0$ is excluded within the tested fit family ($\chi^2$ $5741$ against $70$ on $10$ points); all of this concerns $\delta_{G2}$.

\paragraph{The margin is not small.} Since the $\varepsilon_j$ all have the same sign, the criterion amounts to $X_\infty(t)<c$: the seed must absorb the whole $O(a)$ drift. For $\delta_{G2}$ at $\ell_m=8$ the continuum value is $\times12$ the seed at $n_0=4$ ($\sum\varepsilon=0.075$), $\times5.9$ at $n_0=6$, $\times2.7$ at $n_0=12$ (\heur). The seeds at $\ell_m=8$ have as continuum limit $\ell_m^\infty=3.972\,t=6.0$--$7.1$, below the edge of $U$ ($\approx8$).

\paragraph{A caveat on strong coupling.} The referees record that the one-loop shift is not small where the certified seeds live: $\kappa_1/\beta_0=0.35$--$0.40$ at $\beta_0=1.8,1.6$ (\texttt{review-seed-certified-t22/} \S2.2), and the strong-coupling first-order formula $\delta_{G2}\approx4n\,u^{n^2}$ ($u=I_2/I_1$) reproduces the $n=2$ data to $2$--$14\%$ where the one-loop form fails by factors $20$--$2.7\cdot10^7$. The $\times12$, $\times5.9$, $\times2.7$ extrapolations also concern $\delta_{G2}$ and transfer neither to $e$ nor to $L$. The Lean \texttt{one\_cutoff} charges only the positive increments $(y_{k+1}-y_k)^+$; what matters is then $e_\infty(t)$ in absolute value.

\paragraph{Contrast with the plan v2.} Route B predicts $L(6)-L(4)>0$ at fixed $t$ (the defect \emph{grows} on refining). The data of Section~\ref{sec:v2} give $L(6)-L(4)=-0.032,\dots,-0.012$ at fixed nominal $t=1.6,\dots,2.6$ ($z=-3.0,\dots,-1.5$) and $-0.109,\dots,-0.030$ at fixed $\ell_m$ and $-0.110,\dots,-0.034$ at fixed $t_{\rm eff}=n/(\beta-\kappa_1)$ ($z$ up to $-10$), both compared with an approximately zero residual of the shift model; at fixed nominal $t$ the sign is \emph{opposite} to the predicted one. This is a finite-cutoff discrepancy. The one-loop mechanism therefore does not describe $L$ at $n=4,6$ (the $n=4$ torus has extent $2$ in the shortened direction); the folder's factors $\times12$, $\times6$ for $\delta_{G2}$ are not transferable to $L$. The sign question for $L$ and $e$, as opposed to $\delta_{G2}$, is open; an unreviewed mechanism (a glueball gas that decreases on refining plus flux states that increase) and a pre-registered prediction for $n=8$ are described in Section~\ref{sec:v2}.

\paragraph{What would prove it.} $(\mathrm H^+)$ with summable $\varepsilon_j$ follows from a rate $|X(N;\beta)-X_\infty(N/\beta)|\le C\beta^{-\theta}$, $\theta>0$, at $t$ in a compact set. \cite{SussmanAlpoge2026} assert (M4)(ii) and C-361-13(a)--(b) (\texttt{YM3\_II.tex} ll.\,26292--26298, 26743--26752) a bilateral summable tail for the cubic observable $D_L$ on admitted sequences, conditional on their UV input, with rate of order $K^pL^{-K/10}$. The admitted blocking factors satisfy the much stronger odd-$L$ threshold of C-361-5(7), and the cutoff depends on side and label; the small cube of criterion (2) exceeds $10^{1.42\cdot10^{11}}$ sites per side. Extending this to the required boxes or twists, to dyadic refinements, or to explicit moderate-cutoff errors would require further estimates; the exponential in $\ell^3$ enters the error terms and gives no stated asymptotic for the cutoff $K_{\rm bf}$. The common notation $\kappa_1$ does not identify the one-loop constant with a constant of their statement; the $O(a)$ shift lies within a remainder of order $L^{-K/10}$, so there is no contradiction.

\section{The central gap and an induction rule}\label{sec:middle}

\subsection{The map of the central gap}\label{sec:gapmap}
\texttt{middle-gap-map/} (Claude Opus, 14 December) lists, from the drafts of Sussman and Alp\"oge \cite{SussmanAlpoge2026}, the values of $\beta$ from which their renormalisation-group control starts. \textbf{Review} (GPT, \texttt{review-middle-induction/} \S1): \emph{correct with corrections}; the thresholds are \emph{lower bounds of the conditions of the indicated paths} (exact rational recomputation, labelled \cert\ for the arithmetic, but \asserted\ for the conditions, which are read in drafts declared not vetted by their authors), and none determines the effective threshold of the box inequality or of a different criterion.
\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright}p{4.1cm}>{\raggedright}p{4.0cm}>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
Path & Floor on $\beta$ & Source and caveat\\
\midrule
Fixed-coupling seed coverage & $(0,1.80]$ and $(1.80,2]$ &
\cite{Francescato2026v2,Francescato2026new}; \cert\ under the
respective hypotheses. For ray bounds see Section~\ref{sec:cseed}\\
Theorem~D of S--A (finite renormalisation) & $\beta\ge\gamma^{-2}\ge(2L)^{1602}$, $\log_{10}\ge31447.35$ & odd $L>2.13\cdot10^{19}$; the origin of the exponent $1602$ is stated in Step~13 of \texttt{YM3\_II.tex} (l.\,27108) but not derived in the local text; with the extended list on $L$ one gets $\ge31929.6$ (a factor-two inconsistency between lists, l.\,7592, 9603, 26250)\\
``One cutoff decides'' (BM(1)--(3)) & $\log_{10}\beta>1.42\cdot10^{11}$ (criterion (2)), $6.32\cdot10^{11}$ (criterion (3)) & C-361-5(1)--(3), (7); cubes with more than $10^{1.42\cdot10^{11}}$ sites a side\\
\texttt{YM3\_alt.tex} & $\beta\ge L\,x_s$, $\log_{10}\ge2049.77$ & $L\ge10^{2048.9}$; $x_s$ not explicit\\
Ba{\l}aban & not explicit & ``sufficiently small'' coupling\\
\bottomrule
\end{tabular}
\end{center}
The later fixed-coupling certificates reach $\beta=2$. The
quoted Sussman--Alp\"oge floors refer to the conditions of specific
renormalisation paths; the logarithmic separation from $\beta=2$
is the quoted floor in $\log_{10}\beta$ minus $\log_{10}2$. Relative to $\beta\approx1.81$, the end of the certificates when the map was drawn, there are at least $\approx31447$ orders of magnitude (at least $\approx2050$ with the alternative draft; the referee's figures: $31447.10$ and $2049.51$ relative to $\beta=1.81$). \textbf{The gap lies in the resolution, not in the scale $t$}: at fixed $t$ one needs $n=t\beta$ sites a side. The statement that ``in $t$ there is no gap'' holds only as a \emph{nominal} comparison of scales: the overlap of the certified regions in $t$, and the validity of the box inequality at $t=O(1)$, remain to be proved, and the calibration $\ell_m=3.972\,t(1+0.9/\beta)$ is empirical. The renormalisation step of S--A does not change $t$ (the dilatation keeps $(N,\beta)$) but leaves an effective theory at $\beta_{\rm eff}\gtrsim\gamma^{-2}$ on a torus of $t_{SA}\beta_{\rm eff}$ sites a side: the residual problem is the original one displaced to $\beta\ge10^{31447}$. \textbf{An optimised scenario} (smaller $L$, $\lambda_1=O(1)$, a better rate than $L^{-K/10}$, small $\mathfrak p_0$) in which a Ba{\l}aban-type scheme would start at $\beta\sim10^2$--$10^8$ is a \heur: the referee notes that it has no complete scheme or joint estimate and may figure only as a working hypothesis, without a proved residual floor. The map itself (\texttt{middle-gap-map/}) is not reviewed as a folder.

\subsection{The induction rule and its no-go}\label{sec:rule}
\texttt{induction-rule/} (Claude Fable~5.2, \unrev\ as a folder; refereed by GPT in \texttt{review-middle-induction/} \S\S2--4) asks for a sufficient step rule for the seed along a ray, in the middle band between the last seed and the ultraviolet region. Let $e(n;\beta)=2\log Z(n\times2n\times2n)-\log Z((2n)^3)$ and write the step as $(n,\beta)\to(2n,\beta)\to(2n,2\beta)$. 
Let $P_Q(b)$ be the Wilson expectation of the half-trace averaged
over the plaquettes of the box $Q$. For any size $s$, the rectangular
box has $12s^3$ plaquettes and the cube has $24s^3$, giving
\[
G(s,\beta):=e(s;2\beta)-e(s;\beta)=24s^3\int_\beta^{2\beta}
[P_{s\times2s\times2s}(b)-P_{(2s)^3}(b)]\,db .
\]
The induction step from $n$ uses $s=2n$.
\begin{definition}[Rule $(R_G)$]
For $t=n/\beta$ in a window $I$ and $\beta$ in the middle band: $G(2n,\beta)\le0.0228094$.
\end{definition}
The constant is $0.05-0.0271906$, where $e(n;\beta)\le0.05\Rightarrow e(2n;\beta)\le0.0271906$ at fixed $\beta$ (Lean \texttt{step\_005}, under the model hypotheses of the folder). The loss is allowed \emph{per step}, not summed: each doubling at fixed $\beta$ reabsorbs it. $(R_G)$ is a sufficient condition for the threshold trap $(R0)$ with threshold $0.05$, the weakest member of a family $(R3)\Rightarrow(R2)\Rightarrow(R1)\Rightarrow(R0)$ (bilateral, unilateral step, unilateral envelope, threshold trap; the implications require compatible budgets); it is the mirror of $(B_K)$, which bounds the growth of $\delta$ as $\beta$ \emph{decreases} at fixed lattice. \emph{Honest caveat of the folder:} $(R_G)$ is not small, since $G(2n,\beta)\approx e_\infty(t)-e_\infty(2t)\approx e_\infty(t)$ ($\heur$); the rule says in substance that $e(2n;2\beta)$ is below $0.0228+(\text{something in }[0,0.0272])$, i.e.\ the conclusion within a factor two on the threshold. Its gain is not logical but one of \emph{localisation}: the unknown is one quantity at fixed lattice, measurable and in principle certifiable node by node.

\begin{lemma}[Lemma 1: the rule gives the seed and the gap]\label{lem:rule}
Assume seeds $e(m;\beta)\le0.05$ on every interval $[m/t_b,m/t_a]$ for $m=n_0,\dots,2n_0-1$ ($0<t_a\le t_b<\infty$, $t_b/t_a\ge(n_0+1)/n_0$), and $(R_G)$ at every step used, including the exit from the band of seeds. Then every large $\beta$ has a lattice side $n$ with $e(n;\beta)\le0.05$ and $t_a\le n/\beta\le t_b$, and, with $N=4n$, $m/g^2>0.70/(16t_b)$ on every square slice $M\ge N$, without $(B_K)$ or $(M_\delta)$.
\end{lemma}
\status{\proved\ under these hypotheses (the covering of $[n_0/t_b,\infty)$ by the intervals $[n/t_b,n/t_a]$ and the gap through $P3\_{\rm of}\_e$, $\delta((4n)^3)\le1/560$ and \texttt{row031\_gap\_070} of the Lean files, under the model hypotheses of the Lean files)}{\textbf{corrected under hypotheses, with corrections to the domain} (GPT, \texttt{review-middle-induction/} \S2): the Lemma assumes the seed on all descendants, which with $(R_G)$ needs seeds on each interval above and a control of every step including the exit from the band; if $(R_G)$ ends in the middle band another argument is needed for the tail and for the junction; generating all descendants of a finite base leaves out several integers, almost all the odd ones, so that postulating the rule for every $n$ still leaves the odd blocking factors of S--A to be matched. Transfer to a continuous physical gap needs identification of the limit}

\begin{proposition}[No-go for a reparametrised coupling]\label{prop:nogo}
Consider the family ``Wilson at coupling $\phi(\beta)$'': weight $e^{h(\beta)V-\phi(\beta)E}$, $E=\sum_p(1-\tfrac12\tr U_p)$, with $\phi=\mathrm{id}$ outside the middle band and $\phi(2\beta)=B$ at one interior node (a smooth non-negative bump). It satisfies \emph{all} the properties at fixed $\beta$ (reflection positivity, chessboard estimates, trace norms, inequalities between twist sectors, doubling, the dichotomy), can be made convex in $\beta$ (by a choice of $h$, with $h''=6|\phi''|$), has the same seeds away from the bump and the same asymptotics at fixed volume ($e(n;B)=\log B+O_n(1)$); but the defect at the target coupling is not controlled.
Write $e_\phi(s;\beta)=e(s;\phi(\beta))$ and choose the bump around
the target coupling $2\beta$, away from the initial seed at $\beta$.
Then $e_\phi(2n;2\beta)$ becomes arbitrarily large as $B$ increases
in this construction. The monotone construction with a specified
matching cutoff is treated in Proposition~\ref{prop:nogo15}. Hence $(R_0)$, $(R_G)$ and the versions with \emph{prescribed sufficient budgets} of $(R1)$--$(R3)$ on the reachable step cannot be proved from these inputs.
\end{proposition}
\status{\proved\ (the measure and its properties; cancellation of $hV$ in $e,D_L,\delta$; convexity; violation by the fixed-volume asymptotics of \texttt{monotonicity-cert/}, a detailed sketch)}{\textbf{construction correct; conclusions to be narrowed} (GPT, \texttt{review-middle-induction/} \S3). The \emph{narrow scope} to be kept: the no-go proves the insufficiency of inputs \emph{invariant under reparametrisation of the coupling}, even with convexity added, at fixed coupling; it leaves open proofs using the linear Wilson coefficient or other quantitative information on the coupling. The reading of the rule as ``exactly a law fixing the scale'' (that raising $\beta$ by an octave halves the lattice spacing up to a bounded factor) is a \emph{conditional interpretation}, not a theorem; reading it as an equivalence is an error. To define $\beta_{\rm eff}$ by inverting $e_\infty$ one needs existence, invertibility and control of the profile on the whole interval, and the tolerances $1.12$--$1.67$ on the scale error quoted in the folder are local scenarios ($\numer/\heur$). Whether a sufficient $B$ falls below the UV threshold $\beta_0$ in the variant with $\phi$ increasing is not decided by the fixed-volume asymptotics; Proposition~\ref{prop:nogo15} answers this for thresholds above $5\cdot10^{28000}$}

The added propositions delimit two sets of inputs for a proof of
$(R_G)$. Proposition~\ref{prop:nogo15} uses the normalized Wilson law
at a reparametrized coupling and fixes both ends of that
reparametrization. Proposition~\ref{prop:nogo17} uses a different local
gauge action with linear coupling dependence.

\begin{proposition}[No-go with both ends fixed]\label{prop:nogo15}
There is a smooth increasing bijection $\phi$ of $(0,\infty)$ with $\phi(x)\ge x$, $\phi'\ge\frac12$ and $\phi(x)=x$ for $x\le2$ and for $x\ge5\cdot10^{28000}$, such that for the Wilson theory taken at coupling $\phi(\beta)$, with $e_\phi(s;\beta)=e(s;\phi(\beta))$, one has on the whole window $n=4$, $1.76<\beta\le1.80$
\[
 e_\phi(8;2\beta)>10 .
\]
If moreover $\Delta(4;\beta)\le0.0449$ throughout this window, then
$e_\phi(4;\beta)<0.05$ and $G_\phi(8,\beta)>4454/625$,
where $G_\phi(s,\beta)=e_\phi(s;2\beta)-e_\phi(s;\beta)$.
Thus both the threshold trap and $(R_G)$ fail at the step from the seed.
These defect bounds hold also after multiplication of the weight by
$\exp(Vh(\beta))$, where $V$ is the number of sites and
$h''=6|\phi''|$. This normalization makes $\log Z$ convex.
On both tails the normalized measures and balanced defects agree with
Wilson; in the convex normalization the absolute log partition function
can differ by an extensive affine term.
\end{proposition}
\status{\proved\ for $e_\phi(8;2\beta)>10$ and for the implication
from the seed; the seed is \cert\ under (H2)--(H5) of
\cite{Francescato2026v2}, Theorem~8.2 and its cell data on
$I_3=(1.76,1.80]$}{Claude Opus (\texttt{review-osare-astra-15/}): correct with corrections, applied in \texttt{osare-astra-15/}; statement, seed and deduction checked again by GPT Sol (\texttt{review-note-continuum-v3/}).
The proof uses explicit finite-volume bounds and allows exact matching
of the normalized law above any prescribed $\beta_0\ge5\cdot10^{28000}$.
It gives no decision for matching imposed at the much lower floor
quoted for the alternative draft in Section~\ref{sec:gapmap}.
The reparametrization is smooth; linearity, analyticity in the nominal
coupling and the Wilson slope bounds are outside the inputs preserved}

\begin{proposition}[No-go with a linear action]\label{prop:nogo17}
There is a local, reflection-positive lattice gauge theory on three-dimensional periodic tori with weight $e^{-bE}$, $E\ge0$ independent of $b$, for which the following hold with $e$ and $\Delta$ defined as above from its own partition function; the variance is taken in the normalised Gibbs law at coupling $b$. For every $b\ge0$ and every integer $s\ge1$,
\[
 |\partial_be(s;b)|\le24s^3,\qquad 0\le e(s;b)\le24\,b\,s^3,\qquad \operatorname{Var}_{3\times6\times6,b}(E)<110^2 ;
\]
for each fixed $s\ge3$, $e(s;b)-e_{\rm Wilson}(s;b)\to0$ as $b\to\infty$, where $e_{\rm Wilson}$ is the same defect for the Wilson action; and, for $n=4$ and $1.76<\beta\le1.80$ (that is, $t\in[20/9,25/11)$),
\[
 \Delta(4;\beta)\le0.001986,\qquad e(4;\beta)\le5.2\cdot10^{-6},\qquad
 e(8;2\beta)-e(8;\beta)\ge0.447477 > 19\cdot0.0228094 .
\]
\end{proposition}
\begin{proof}
Use independent probability Haar on each oriented link, with the reverse
link its inverse. Put $q=32$, $d=q-1$, $c=7/4$, $\lambda=q^{-6}$ and
$\epsilon=2\lambda$. A link takes values in $SU(2)\times(\mathbb Z/q)^3$.
For a plaquette normal to axis $i$, let $u$ be half the trace of the
$SU(2)$ curvature, $z=(z_1,z_2,z_3)\in(\mathbb Z/q)^3$ its finite curvature
and $z_i$ the component paired with axis $i$. Set $E=\sum_p E_p$ with
\[
E_p=c(1-\mathbf1_{z_i=0})+\lambda[2-\mathbf1_{z=0}(1+u)] .
\]
Cubic symmetries permute the finite factors with the axes. The minimum
of $E_p$ occurs precisely at identity curvature. The two indicators
are averages of characters, and $1+u$ is of positive type. Closure under
products and the exponential series gives a central plaquette weight
of positive type. In each time direction, take the product of the
positive link convolution kernels, project onto the gauge-invariant
slice space by Haar averaging, and multiply by the square root of the
spatial weight on either side. The product commutes with the projection.
The resulting transfer operator $T$ is positive semidefinite and trace
class. The periodic integral is $\operatorname{Tr}T^L$ at time length
$L$, with periodic identifications also at $L=1,2$. Bond-plane reflection
positivity follows by contracting the two halves with the positive
kernels, and site-plane positivity by conditioning on the slice fields.
In particular $(\operatorname{Tr}T^s)^2\ge\operatorname{Tr}T^{2s}$.

Write a subscript $0$ for the model at $\lambda=0$. Each active finite
component then lives in independent coordinate planes. Their Haar
plaquette curvatures are uniform subject to zero total curvature in
$\mathbb Z/q$; the shifts generated by links span the zero-sum subspace,
as can be seen using a dual spanning tree. Projection onto zero sum
with the $q$ characters gives the area-$A$ partition function
$m^A(1+dr^A)$, where $m=(1+d e^{-cb})/q$ and
$r=(e^{cb}-1)/(e^{cb}+d)$. In the directional defect the planes normal
to the short side cancel, and the other two orientations supply $2s$
planes each. Hence, with $H(x)=2\log(1+dx)-\log(1+dx^2)$,
\[
e_0(s;b)=4sH(r^{2s^2}),\qquad
\Delta_0(s;b)=24s\log(1+dr^{s^2})-6s\log(1+dr^{4s^2}).
\]
For a box with $M$ plaquettes, $-bM\epsilon\le F-F_0\le0$, where
$F=\log Z$. In either balanced defect this bounds the absolute error
by $bM_s\epsilon$, with $M_s=24s^3$, the number of plaquettes in
the larger box. The increment at $s=8$ therefore incurs an error of
at most $3\beta M_8\epsilon<1.3\cdot10^{-4}$.
On the stated window, $0.3934\le r(\beta)\le0.4111$ and
$0.93656<r(2\beta)<0.94441$. The inequalities
$t-t^2/2\le\log(1+t)\le t$ and the monotonicity of $H$ verify
the initial ceilings. At $s=8$, $r(\beta)^{128}<10^{-49}$ and
$0.00022733<r(2\beta)^{128}<0.00066093$. Keeping the tighter
endpoint bounds from the rational exponential and logarithm estimates
in \texttt{review-note-continuum-v3/check.py} gives $0.44939<32H(r(2\beta)^{128})<1.29759$.
Together with the perturbation bound this proves the claimed loss.

For the global bounds, $0\le E\le(c+\epsilon)M$ gives real
analyticity of $F$ at finite volume, with $F'=-\langle E\rangle$ and
$F''=\operatorname{Var}_b(E)$. In the reference model, the zero-sum
constraint on each plane has probability at least $1/q$ under the
tilted independent plaquette law. Centering at the unconditional
mean and using independence between planes gives $F_0''/M\le K=qc^2/4$.
For $h=10^{-4}$, convex secants and $F-F_0\in[-bM\epsilon,0]$
give $|F'-F_0'|/M\le Kh/2+(4+h)\epsilon/h<0.002$ on $[h,4]$.
For $0<b<h$ use a left secant of length $b$, and at zero compare
Haar means. The reference probability of a nonzero curvature in a
plane of area $A$ is
\[
p_A=p\frac{1-r^{A-1}}{1+dr^A},\qquad p=d(1-r)/q .
\]
It increases with $A$, and $p-p_A\le5/6$ for $A\ge2$ by separating
$r\ge1/6$ from $r\le1/6$. Thus $e_0'/M_s=(2c/3)
(p_{4s^2}-p_{2s^2})$ lies in $[0,(2c/3)(5/6)]$. The two derivative
errors leave $|e'|/M_s<1$. For $b\ge4$, $-F'/M$ is decreasing
and is bounded by $cd/(e^{4c}+d)+0.002<0.06$ at $b=4$.
This also gives $|e'|<M_s$ there. Integrate from $e(s;0)=0$.

On $3\times6\times6$, $M=324$. For $b\le4$, the density with
respect to the reference law is at most $(1-4M\epsilon)^{-1}$.
Centering $E_0$ at its reference mean and the perturbation at the
midpoint of its range gives
\[
\operatorname{Var}_b(E)\le
\frac{3KM}{2(1-4M\epsilon)}+\frac34(M\epsilon)^2<110^2 .
\]
For $b\ge4$, $\langle E^2\rangle\le(c+\epsilon)M\langle E\rangle
<0.06(c+\epsilon)M^2<110^2$.

For a fixed torus of $v$ sites with sides at least three, use the
Wilson equivalent $Z_W(b)\sim A_T b^{-(3v-1)}$ in the normalization
$E_W=\sum_p(1-u)$, with $0<A_T<\infty$ (proved in \texttt{osare-astra-17/}, \S5).
Each finite component has $q^{v-1}$ tree assignments and $q^3$ flat
holonomy assignments among $q^{3v}$ link assignments. On the resulting
flat event for all three components, $E=\lambda E_W$;
off that event the energy is at least $2\lambda$. Consequently
\[
 Z(b)=q^{6-6v}Z_W(\lambda b)+O(e^{-2\lambda b}),\qquad
 Z(b)/Z_W(b)\sim q^{6-6v}\lambda^{1-3v}=q^{12v}.
\]
The volume term in the logarithm cancels in $e$. This proves the
pointwise limit at each fixed $s\ge3$.
\end{proof}
\status{\proved}{GPT Astra supplied the construction; Claude Opus
checked it in \texttt{review-osare-astra-17/}, with corrections.
GPT Sol (\texttt{review-note-continuum-v3/}) checked the reconstruction, arithmetic and scope in the draft of version 3, with corrections applied here}

\noindent\textbf{Scope of the counterexamples.}
Propositions~\ref{prop:nogo} and~\ref{prop:nogo15} exclude a deduction
from the stated fixed-coupling inputs invariant under reparametrization,
even with convexity of the log partition functions after the
specified extensive correction. Proposition~\ref{prop:nogo17} excludes a deduction
from the joint assumptions of local reflection positivity, linear
coupling dependence, real analyticity and convexity of finite-volume
log partition functions, the stated Lipschitz and variance estimates,
the stated seed ceilings and fixed-volume agreement of the directional
defect in the limit of infinite coupling. The reference planes have
characteristic area $1/(-\log r)$, which grows by a factor between 14
and 16 across the coupling step; this explains the large loss in this
example. The perturbing coupling is $\lambda\beta<2\cdot10^{-9}$ in the
seed window. In the full example $e(8;b)\ge108.6$ for $6\le b\le10^5$,
despite the pointwise limiting agreement of the defects. The Wilson
rule remains open. Arguments can use further inputs, for example the
specific Wilson plaquette weight, exact seed values, one plaquette
function shared by all orientations, or a quantitative ultraviolet
estimate with a size range and a threshold.
A simpler choice with the same properties, apart from the numerical values of the seed ceilings, $q=13$, $c=\frac32$, $\lambda=13^{-6}$, with an increment $\ge0.173656$, is recorded by the referee in \texttt{review-osare-astra-17/} and was not refereed in turn.

The construction in Proposition~\ref{prop:nogo15} quantifies the
reparametrization argument of Proposition~\ref{prop:nogo} with
explicit rectangular partition-function bounds and a prescribed
matching cutoff. The plane computation in Proposition~\ref{prop:nogo17}
uses the two-dimensional torus character expansion. The combination
of the plane loss and the fixed-volume Wilson comparison is the
feature used for the stated coupling-step counterexample.
For comparison, van Enter and Shlosman \cite[Eq.~(5), Theorem~5]{vanEnterShlosman2005}
prove thermodynamic first-order transitions in dimension at least
three for sufficiently nonlinear narrow-well plaquette potentials,
including the $U(1)$ interaction proportional to
$-[(1+\cos\theta_p)/2]^p$ at large $p$. Their result concerns phase
coexistence for those actions. The loss tested here is a finite-volume
difference across a prescribed coupling step.

\begin{proposition}[$SU(2)$ in 2D]\label{prop:rule2d}
For two-dimensional Wilson $SU(2)$ let $S_A=\sum_{\nu\ge1}u_\nu^A$
with $u_\nu=I_\nu(\beta)/I_1(\beta)$, and
$e_2=2\log S_A-\log S_{2A}$. Let $S_A^\pm$ be the lower and upper
sums obtained from the two-sided Riccati bounds on $-\log u_\nu$,
and set $e^\pm=2\log S_A^\pm-\log S_{2A}^{\mp}$.
The limit profile $e_\infty(\tau)$ uses
$S_\infty(\tau)=\sum_{\nu\ge1}\exp[-\tau(\nu^2-1)/2]$ in the same
logarithmic difference at $\tau$ and $2\tau$. For fixed
$\tau=A/\beta>0$ the full series satisfy
$|e^\pm(A,\beta)-e_\infty(\tau)|\le C(\tau)\tau/\beta$.
In particular $e_2(4A;4\beta)\le e_2(A;\beta)+R(A,\beta)$ with
$R=e^+(4A,4\beta)-e^-(A,\beta)=O_\tau(1/\beta)$.
\end{proposition}
\status{\proved\ (comparison of Riccati equations for $r_n=I_{n+1}/I_n$ with two-sided bounds, $0\le x-\operatorname{arsinh}x\le x^2/2$); numerical checks ($36$ in binary64, $R\beta\le1.38$ on the computed values, ratio to the one-loop form $\to0.9998$) are $\numer$}{\textbf{correct with a completion of the proof} (GPT, \texttt{review-middle-induction/} \S4): the estimate concerns the full series, or truncations growing with controlled tail; a constant uniform down to $\tau=0$ is outside this estimate; the numbers are floating point}
The computed values are numerical, including the comparison with the
one-loop choice $\kappa=1/2$ and the negative loss observed at the
sampled nodes of the shifted step $\beta\mapsto4\beta-3/2$.

\noindent\textbf{A spectral criterion.} The fixed-coupling spectral criterion of \cite{Francescato2026new}
gives a gap on rectangular slices with both sides at least $2s$
from an admissible seed at side $s$. For example, $e(s)\le0.1301$
is sufficient for $s\ge20000$ under the structural hypotheses.
At $\beta=2$ the node certificate gives a gap above $0.427936$
on slices with both sides at least six. These are fixed-coupling
applications.
The criterion was refereed by Claude Opus (\texttt{review-osare-astra-13/}, \texttt{-14/}, editorial corrections), and its implications are formalised in Lean (\S13 of \texttt{lean-pilot/}).
The fixed-coupling purity bootstrap comes from
\cite{OpenAIHaldane2026}; Grover extends it to higher-dimensional
hypercubes \cite{Grover2026}. For rectangular slices, compare the
total-purity criterion of \cite{ClaudeOspina2026} and the directional
criterion of \cite[Theorem~BH]{SussmanAlpoge2026}.
The coupling-step obstructions concern a separate implication.

\noindent\textbf{The rule and the ultraviolet comparison.}
The step rule is sufficient for the induction in
Lemma~\ref{lem:rule} under its seed and domain hypotheses. The
ultraviolet comparison cited in Section~\ref{sec:uvpert} concerns
admitted sequences and a summable tail for a cubic observable. An
application to this induction requires a comparison for its directional
defect, its steps and the junction to the ultraviolet range. The
counterexamples exclude the specified sets of inputs. Quantitative
control of the scale is one possible route to a Wilson estimate.

\section{What is missing, precisely}\label{sec:missing}

By Corollary~\ref{cor:band} and Theorem~\ref{thm:CPp} (whose logical part is checked in Lean, with the hypotheses listed in Section~\ref{sec:CP}), the uniform gap and uniform confinement follow from (S), or from (S) on one ray plus $\bK$. Two ways of closing remain, and the certified results of Section~\ref{sec:cseed} and the data of Section~\ref{sec:num} do not close either.

\paragraph{(A) The seed along the whole ray.} A sufficient route is a seed $\delta(N^3;N/t_*)\le\eta<1/160$
on the relevant ray, together with $(B_K)$ and the margin in
Theorem~\ref{thm:CPp}. A seed on the band as in (S) gives the other
route of Corollary~\ref{cor:band}. A directional seed can be used via
the change of size in Section~\ref{sec:rank2}. The step rule $(R_G)$
gives an induction under the initial intervals, coverage and
junction requirements of Lemma~\ref{lem:rule}. The no-go results show
that the specified invariant or structural inputs do not suffice to
establish this rule for their respective classes of models. What exists: certified values at isolated points up to $\beta\le1.81$ and at $\beta=2$ (the node $(5;2)$ of the ray $t_*=5/2$, with thin margins, Sections~\ref{sec:cseed} and~\ref{sec:osa10}), and the bridge $[1.6,1.80725]$; at $n=3$ the later article \cite{Francescato2026new} certifies, under the same kind of hypotheses, $e(3;\beta)\le0.055126704135$ on the whole interval $(1.80,2]$; at best $n\le5$ on a ray; numerical values of $e$ at $n=4,6$ for $\ell_m=8$--$11$ (Section~\ref{sec:v2}), below $0.05$ at $3\sigma$ for $n=6$ at $\ell_m\ge8$ and $n=4$ at $\ell_m\ge10$, below $0.0758$ at $n=4$, $\ell_m=8,9$; no sustained growth of $\delta_{G2}$ for $n=4,\dots,12$ at $\ell_m=8$. With $n=8$ added (Section~\ref{sec:v2}, not reviewed), the numerical seed is below $0.05$ at $3\sigma$ on seven of eight rays ($t\ge1.62$), with ceilings $0.002$--$0.010$ at $t\ge1.79$: evidence at large physical size, not a bound uniform in $n$. The seed of the continuum on the rays of the $n\le6$ points is below $0.05$ in all models only for $n=6$, $\ell_m=11$ ($t\approx2.1$), and undetermined to within a factor $\ge10$ for $t\lesssim1.8$. The tools that do \emph{not} suffice, proved in Section~\ref{sec:nogo}: positivity, reflection positivity, Griffiths and convexity (Ising), Gaussian structure (the counterexample), fixed-$\beta$ results (Section~\ref{sec:noarea}); and the regularity hypotheses carry no information distinguishing $SU(2)$ from the photon (Section~\ref{sec:villain}).

\paragraph{(B) A cutoff seed with a quantitative ultraviolet tail.}
This route requires a certified cutoff with
$x_J(t)+E_J<\theta_L=(L-1)^3/160$, where
$x_J=D_L(N_J,\beta_J)$, and an explicit tail bound
$E_J=\sum_{j\ge J}\varepsilon_j$ for that cutoff, observable and
sequence. The fixed-coupling band through $\beta=2$ supplies a
different seed ceiling. The cost estimates in
\texttt{continuum-push/}, Section~2, are historical projections for
particular implementations and sizes. The coupling range attainable
with further development remains to be determined. This is a quantitative $(\mathrm H^+)$ (``one cutoff decides''). For the tail, the perturbative shift $\beta\to\beta-\kappa_1$ (Section~\ref{sec:uvpert}) suggests $\varepsilon_j\propto g_j^2$ but is not proved, is questioned by the sign of $L$ in the plan v2, and is not small at the certified $\beta$; the assertion of Sussman and Alp\"oge (M4)(ii), C-361-13 (\texttt{YM3\_II.tex} ll.\,26292--26298, 26743--26752) is conditional on their whole manuscript, with thresholds astronomically large (C-361-5(7), l.\,26250: blocking factor above $2.13\cdot10^{19}$, cubes with more than $10^{1.42\cdot10^{11}}$ sites a side); Ba{\l}aban's estimates \cite{Balaban1985} are $O(1)$ at fixed physical size in the reading of \texttt{continuum-hplus/}, with no residue estimate for two 3D tori. The gap between $\beta\approx2$ and these floors is a gap in resolution, of at least $\approx2050$ orders of magnitude, not in the scale $t$.

\paragraph{What is not at issue.} The conditional theorems of Section~\ref{sec:CP} are lattice statements uniform in the spacing. The construction of a limit theory with Osterwalder--Schrader axioms, the existence of the continuum limit of correlators and the identification of the limit are separate (and, for Ba{\l}aban's programme, ultraviolet) questions that this note does not touch.

\section{Statement on AI assistance, responsibility and verification}\label{sec:decl}
\paragraph{How the work was done.} Language models contributed substantially to proofs, code, calculations, drafting and review. For each item we identify the recorded contributor and reviewer where documented; replay, formal verification in an abstract model, and review of mathematical arguments are distinct things. The models belong to three families: Claude (Anthropic: Opus~5.5, Sonnet~5.5, Fable~5.2); GPT (OpenAI: GPT-6.x in the Sol and Astra variants, via Codex); and DeepSeek in the fixed-$\beta$ work cited from \cite{Francescato2026v2} and in one review of version~3. Recorded contributors: Theorems CP, CP$'$, Corollary~K and the Monte Carlo of Section~\ref{sec:numM}, Claude Fable~5.2 (referee of CP$'$: GPT-6); the reductions of Section~\ref{sec:seed}, the toy models of Section~\ref{sec:nogo} and the certified seeds of Section~\ref{sec:cseed}, GPT Astra (refereed by Claude Opus); Propositions~\ref{prop:nogo15} and~\ref{prop:nogo17}, GPT Astra (refereed by Claude Opus and GPT Sol (\texttt{review-note-continuum-v3/})); the coverage map, Claude Sonnet~5.5 (its early sections refereed by a GPT model); the perturbative analysis of Section~\ref{sec:uvpert}, Claude Opus (not reviewed); the analysis of the plan v2, refereed by Claude Opus. The Lean formalisation of CP$'$ in \texttt{lean-pilot/} checks only the logical model and specified rows (CP$'$: GPT-6, correct with corrections). \textbf{Band corollary} (Corollary~\ref{cor:band}): a direct deduction in this draft; checked by GPT/Codex in \texttt{review-note-continuum/}; that referee shares the GPT family with Astra, so it is not a review by a different family, and the condition of a different-family referee for the whole manuscript remains unmet. The additions of version 3: GPT Astra supplied the two constructions, which Claude Opus checked
in their original records and then adapted for this draft. A GPT model review (GPT Sol, \texttt{review-note-continuum-v3/}) independently checked the v3 additions and the
specified cross-references, including the reconstruction and
arithmetic of Proposition~\ref{prop:nogo17}. This is a different-family
review of the additions drafted by Claude Opus. The mathematical
reviewer shares the GPT family with Astra. The review does not certify
the Wilson matrix rows or constitute a review of the full manuscript. Its ten corrections, largely in its own wording, are applied. The corrected additions were then read by a model of a third family (DeepSeek V4.1 Flash, \texttt{review-note-continuum-v3b/}), which recomputed the constants, compared the text with the two source records without re-proving every lemma, and reported four editorial points and no mathematical error. The final editorial changes, two of them found by Claude Opus when checking that report, were not reviewed again. The rest of this draft was composed by Claude Sonnet~5.5 from the project records, quoting the statements and their declared review status; constants were recomputed where indicated; we do not infer who derived the band. A replay on the same host tests reproducibility only. The project records report no human expert peer review. \textbf{No human expert has reviewed the proofs, the code or this note.} Every \proved\ label should be read as a claim to be checked.

\paragraph{Responsibility.} Alberto Francescato is the author and takes responsibility for the text. Author accountability and review by a human expert are distinct facts: the first is stated here, the second has not yet taken place. Contact: \href{mailto:altair_veyr@proton.me}{\texttt{altair\_veyr@proton.me}}.

\begin{center}
\footnotesize
\begin{longtable}{@{}>{\raggedright}p{3.3cm}>{\raggedright}p{4.0cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\caption{Results used, their folders and declared review status.}\label{tab:verif}\\
\toprule
Result & Folder & Review status\\
\midrule
\endfirsthead
\toprule
Result & Folder & Review status\\
\midrule
\endhead
Lemma A$'$, Corollary K, Theorem CP & \texttt{continuum-push/} & not reviewed as a folder; the passage in CP re-derived by the referee of CP$'$ (GPT-6)\\
Theorem CP$'$ & \texttt{monotonicity-M/}, \texttt{review-monotonicity-M/} & GPT-6: correct with corrections; serious gap in the Monte Carlo statistics (bias of $e_{\rm ref}$)\\
Band corollary (Cor.~\ref{cor:band}) & this note, \texttt{review-note-continuum/} & GPT/Codex: correct; same family as Astra, not a different-family review\\
Lean formalisation of CP$'$ (logical part) & \texttt{lean-pilot/} \S11 & verified by Lean, no \texttt{sorry}, standard axioms only; no model referee of the statements recorded; constant $0.018$ proved, $0.306$ only as hypothesis\\
Criterion $K\le1.79$, ceiling $2s$ & \texttt{osare-astra-6/}, \texttt{review-continuum-dic14/} \S7 & folder not reviewed; ceiling checked by Claude Opus ($\proved$ for exact $L$)\\
Two slices, rank-two doubling, threshold $0.0758$ & \texttt{osare-astra-5/}, \texttt{review-continuum-dic14/} \S1 & Claude Opus: correct with corrections of scope; table reproduced independently\\
(K4), four points, zero-free regions & \texttt{osare-astra-4/}, \texttt{review-osare-astra-4/} & Claude Opus: correct with editorial corrections\\
2D $SU(2)$, $U(1)$ Villain & \texttt{continuum-toy/}, \texttt{review-continuum-dic14/} \S3 & Claude Opus: correct with minor corrections\\
Gaussian $(\mathrm H^+)$, counterexample & \texttt{continuum-hplus/}, \texttt{review-continuum-dic14/} \S4 & Claude Opus: correct\\
Monotonicity at the extremes & \texttt{monotonicity-cert/}, \texttt{review-continuum-dic14/} \S2 & Claude Opus: correct; $\cert$ reproduced byte for byte\\
Ising 2D & \texttt{monotonicity-M/}, \texttt{review-monotonicity-M/} & GPT-6: counterexample \proved; universal sublevel statement grid only\\
Coverage map \S\S4--7 & \texttt{coverage-map/}, \texttt{review-coverage-map/} & \S\S4--7 not reviewed; early sections refereed by GPT as a map of scenarios\\
Plan v2 (592 jobs) & \texttt{seed-v2-analysis/}, \texttt{review-seed-v2/} & analysis not reviewed as a folder; Claude Opus: all eight verdicts reproduced; conditions of the thresholds not verified; seed of the continuum undetermined for $t\lesssim1.8$\\
Certified seeds $t=30/17$ & \texttt{seed-certified/}, \texttt{review-seed-certified/} & Claude Opus: correct ($n=2$), correct with corrections of exposition ($n=3$)\\
Certified seeds $t=5/2$, $20/9$ & \texttt{seed-certified-t22/}, \texttt{review-seed-} \texttt{certified-t22/} & Claude Opus: $n=2,3$ correct; $n=4$ corrected values; factor $8837$ an artefact\\
Bridge to $1.807$, one-sided bound & \texttt{tail-t25/}, \texttt{review-tail-t25/} & Claude Opus: correct; no point of the bridge beyond $1.80725$; $K$ bound useless\\
Slice $3\times3$, nodes $1.81$ and $2$ (OSA10) & \texttt{seed-3x3/}, \texttt{review-seed-3x3/} & Claude Opus: code correct; $e(3)$ at $1.5,1.8,1.81$, $e(5)$ at $1.8,1.81$ reproduced in exact rationals; $\beta=2$: provenance, merge and arithmetic checked, not the $31558$ rows one by one; thin margins\\
Central-gap map, induction rule & \texttt{middle-gap-map/}, \texttt{induction-rule/}, \texttt{review-middle-induction/} & GPT: correct with corrections (map: thresholds are lower bounds of conditions; rule: Lemma~1 under hypotheses, Prop.~\ref{prop:nogo} with narrower scope, Prop.~\ref{prop:rule2d} with a completion); folders not reviewed as such\\
No-go with both ends fixed (Prop.~\ref{prop:nogo15}) & \texttt{osare-astra-15/}, \texttt{review-osare-astra-15/} & Claude Opus: correct with corrections. GPT Sol: statement, seed provenance and deduction checked against OSA15. DeepSeek: constants recomputed, text compared with the sources\\
No-go with a linear action (Prop.~\ref{prop:nogo17}) & \texttt{osare-astra-17/}, \texttt{review-osare-astra-17/} & Claude Opus: correct with corrections. GPT Sol: construction and arithmetic checked independently; corrections to proof text and scope. DeepSeek: constants recomputed, text compared with the sources\\
Prediction $n=8$, mechanism of the sign of $L$; data $n=8$ & \texttt{sign-of-L/}, \texttt{seed-n8/} & not reviewed (prediction pre-registered, sha256 above; data analysis not refereed)\\
Spectral criterion (gap on every slice) & \texttt{osare-astra-13/}, \texttt{-14/}, \texttt{review-osare-astra-13/}, \texttt{-14/}; Lean \S13 & Claude Opus: correct, editorial corrections; Lean checks the indicated implications, no \texttt{sorry}. See also \cite{Francescato2026new} for the fixed-coupling cell results and their separate review status\\
Perturbative increments (route B) & \texttt{uv-perturbative/} & not reviewed; sign contradicted by plan v2 data\\
Fixed-$\beta$ theorems FB, AL & \cite{Francescato2026v2} & model referees only, certificate hypotheses not all discharged\\
Manuscript of Sussman--Alp\"oge & \texttt{sa-3d/src/} & declared by its authors as LLM-written and not vetted; cited by statement and line\\
\bottomrule
\end{longtable}
\end{center}


\begin{thebibliography}{10}

\bibitem{Balaban1985}
Tadeusz Ba{\l}aban.
\newblock Ultraviolet stability of three-dimensional lattice pure gauge field
  theories.
\newblock {\em Communications in Mathematical Physics}, 102:255--275, 1985.
\newblock Cited from the project survey \texttt{lit-2026/}; statements quoted
  from memory there, paper not opened.

\bibitem{Chatterjee2018YMprob}
Sourav Chatterjee.
\newblock {Y}ang--{M}ills for probabilists, 2018.
\newblock arXiv:1803.01950.

\bibitem{ClaudeOspina2026}
{Claude (Anthropic)}.
\newblock Total-purity recursion, arbitrary aspect ratios, a conditional
  third-law converse and gauge-invariant {W}ilson transfer matrices:
  refinements of the higher-dimensional purity test for lattice mass gaps.
\newblock Operated by Juan Ospina. rStation, Yang--Mills problem, paper 4, v1,
  2 December 2026; \url{https://rstation.ai/problems/yang_mills/papers/4},
  2026.
\newblock Preprint written by an AI system and not peer reviewed; Theorem~A was
  audited in a project model review; its other proofs and certificates have not
  been verified by us.

\bibitem{Francescato2026new}
Alberto Francescato.
\newblock A spectral criterion for the gap on every rectangular slice, a unique
  limit along all periodic tori, and the string tension for three-dimensional
  {W}ilson {$SU(2)$} lattice gauge theory.
\newblock Version 3 (22 December 2026), preprint hexagon:2612.03348v3;
  \url{https://hexagonmath.org/2612.03348}; not peer reviewed, checked by model
  referees only, 2026.

\bibitem{Francescato2026v2}
Alberto Francescato.
\newblock A volume-uniform transfer-matrix gap, a unique limit along periodic
  tori in common dyadic windows and an area law for three-dimensional {W}ilson
  {$SU(2)$} lattice gauge theory at every coupling $0\le\beta\le1.80$.
\newblock Version 2 (13 December 2026), preprint hexagon:2612.00919v2;
  \url{https://hexagonmath.org/2612.00919}; not peer reviewed, checked by model
  referees only, 2026.
\newblock Cited as FB (gap, limit, vacuum) and AL (area law).

\bibitem{Francescato2026v1}
Alberto Francescato.
\newblock A volume-uniform transfer-matrix gap and a unique periodic
  infinite-volume limit for three-dimensional {W}ilson {$SU(2)$} lattice gauge
  theory at every coupling $\beta\in[1.50,1.80]$: a computer-assisted proof.
\newblock Version 1, preprint hexagon:2612.00919v1 (9 December 2026);
  \url{https://hexagonmath.org/2612.00919}, 2026.
\newblock Identifier as recorded in the public repository README; Hexagon is
  not arXiv.

\bibitem{GoepfertMack}
Markus G{\"o}pfert and Gerhard Mack.
\newblock Proof of confinement of static quarks in 3-dimensional {U(1)} lattice
  gauge theory for all values of the coupling constant.
\newblock {\em Communications in Mathematical Physics}, 82(4):545--606, 1982.
\newblock DOI \url{https://doi.org/10.1007/BF01961240}; earlier DESY report
  DESY 81-036 (1981).

\bibitem{Gross1983}
Leonard Gross.
\newblock Springer article bf01210842 (title not recorded in the project
  files).
\newblock \url{https://link.springer.com/article/10.1007/BF01210842}, 1983.
\newblock Only the abstract was read, by the project and by its referee:
  massless fixed-charge Villain limit; details not reopened.

\bibitem{Grover2026}
Tarun Grover.
\newblock Extensions of the {H}aldane gap proof: higher dimensions, near
  degeneracy, fermions and tensor-network states.
\newblock arXiv:2611.07400v1 (5 November 2026);
  \url{https://arxiv.org/abs/2611.07400v1}, 2026.
\newblock Sections and appendix read in the project survey
  \texttt{lit-update-dic/}; the proofs were not re-examined by us.

\bibitem{Moore1997}
Guy~D. Moore.
\newblock arxiv:hep-lat/9709053 (title not recorded in the project files).
\newblock arXiv:hep-lat/9709053, Eq.~(25); read in the project folder
  \texttt{uv-perturbative/}, 1997.
\newblock Used only for the one-loop constant $\kappa_1$ in an unreviewed
  calculation; the year and the title are not recorded in the project files.

\bibitem{OpenAIHaldane2026}
{OpenAI}.
\newblock The periodic spin-one {H}aldane gap.
\newblock OpenAI Math Release, preprint dated 24 September 2026;
  \url{https://github.com/openai/math/blob/main/preprints/The-periodic-spin-one-Haldane-gap-September-24-2026/paper.pdf},
  2026.
\newblock Origin of the purity bootstrap used here; collective author; not
  verified by us.

\bibitem{SussmanAlpoge2026}
Ethan~W. Sussman and Levent Alpoge.
\newblock {Y}ang--{M}ills-{LLM}-experiment (documents ym3\_i, ym3\_ii, ymm2).
\newblock GitHub repository; file \texttt{YM3/YMM2.pdf} read at commit 52cee13
  (revision of 27 October 2026); work in progress, declared largely written by
  LLMs and not vetted, 2026.
\newblock \url{https://github.com/ethanwsussman/Yang--Mills-LLM-experiment}.

\bibitem{TomboulisYaffe1985}
Eduardo~T. Tomboulis and Laurence~G. Yaffe.
\newblock Finite temperature {$SU(2)$} lattice gauge theory.
\newblock {\em Communications in Mathematical Physics}, 100:313--341, 1985.
\newblock the twist-implies-area inequality is used in the form recorded in the
  project folder \texttt{vortex-bounds/}; the source was not reopened for this
  version.

\bibitem{vanEnterShlosman2005}
Aernout C.~D. van Enter and Senya~B. Shlosman.
\newblock Provable first-order transitions for nonlinear vector and gauge
  models with continuous symmetries.
\newblock {\em Communications in Mathematical Physics}, 255:21--32, 2005.

\end{thebibliography}
\end{document}